\documentclass[10pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{longtable}
\usepackage[T1]{fontenc}
\usepackage{hyperref}
\hypersetup{pdftitle={Butson towers and high-rank Hadamard matrices},
  pdfauthor={Alexander Kolpakov}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\GS}{\operatorname{GS}}
\newcommand{\Circ}{\operatorname{Circ}}
\title{Butson towers and high-rank Hadamard matrices}
\author{Alexander Kolpakov}
\date{28 November 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct real Hadamard matrices of forty-nine new orders and obtain
seventeen new infinite families. The constructions are explicit: we prove
the Gram identities and show that every final entry is $1$ or $-1$.
\end{abstract}

\section{Results and conventions}

A \emph{sign matrix} is a real matrix with entries in $\{1,-1\}$.
A real Hadamard matrix of order $n$ is an $n\times n$ sign matrix $H$
satisfying $HH^{\mathsf T}=nI_n$, where $I_n$ is the identity matrix.
This identity implies $H^{-1}=H^{\mathsf T}/n$, so the rank of $H$ is $n$.
Throughout the paper, ``new'' means new to the best of the author's
knowledge. Section~\ref{sec:comparison-main} discusses known orders and matrix
equivalence; Appendix~\ref{app:comparisons} gives the full comparison data.

\begin{theorem}\label{thm:main}
Real Hadamard matrices exist at each of the following forty-nine new orders:
\[
\begin{gathered}
7572,\quad17668,\quad22716,\quad26168,\quad26968,\quad32812\\
42808,\quad42908,\quad44728,\quad55288,\quad58052,\quad66328\\
73196,\quad75128,\quad78244,\quad80728,\quad82168,\quad86168\\
91288,\quad91768,\quad93388,\quad98436,\quad108532,\quad118628\\
128724,\quad133772,\quad148916,\quad153964,\quad169108,\quad174156\\
184252,\quad199396,\quad229684,\quad234732,\quad244828,\quad259972\\
275116,\quad295308,\quad320548,\quad386172,\quad2985892,\quad4772884\\
13001124,\quad15131380,\quad31305172,\quad38816596,\quad47251804,\quad68806764\\
291145924.
\end{gathered}
\]
They also exist at every order in the following seventeen families:
\[
\begin{gathered}
7572\cdot5^r,\qquad17668\cdot13^r,\qquad22716\cdot17^r\\
32812\cdot3^r,\qquad78244\cdot61^r,\qquad128724\cdot101^r\\
153964\cdot121^r,\qquad174156\cdot137^r,\qquad15131380\cdot109^r\\
32812\cdot25^r,\qquad93388\cdot73^r,\qquad199396\cdot157^r\\
229684\cdot181^r,\qquad244828\cdot193^r,\qquad295308\cdot233^r\\
13001124\cdot10301^r,\qquad38816596\cdot30757^r\\
(r\in\mathbb Z_{\geq0}).
\end{gathered}
\]
\end{theorem}

A bar denotes complex conjugation, and $A^*=\overline A^{\mathsf T}$ is the conjugate transpose
of a matrix. We call a square complex matrix of order $n$ \emph{flat} if every
entry has absolute value $1$. A Butson matrix
$\mathrm{BH}(n,k)$ is a flat matrix $B$ whose entries are $k$th roots of
unity and for which $BB^*=nI_n$.
For an arbitrary matrix satisfying $BB^*=wI_n$, we call $w$ its
\emph{Gram scale}. When constructing a Hadamard matrix, we also
prove $w=n$.
Matrices and vectors are indexed starting at $0$.
The symbol $\delta_{x,y}$ is $1$ if $x=y$ and $0$ otherwise.
For a prime $p$, $\F_p=\mathbb Z/p\mathbb Z$ is represented by
$0,\ldots,p-1$, with arithmetic reduced modulo $p$.

We use \emph{Butson tower} as a descriptive name for a finite chain of
restrictions of scalars applied to a matrix satisfying a Gram identity,
starting with a Butson matrix or one of the explicitly defined weighted
sources below. At each step we keep track of the scalar action,
involution and trace form. A tower may consist of a single restriction. We allow nonflat
intermediate matrices, but prove flatness for the final matrix directly
from its entries. Restriction of scalars and Butson morphisms are
classical; our starting point was Egan and \'{O}~Cath\'ain's recent
work~\cite{complete-morphisms}, together with the earlier
constructions~\cite{morphisms,matrix-homomorphisms,unreal}.

The scalar restrictions start from a vector-valued function on $\F_{631}$
whose correlation identity is proved in Appendix~\ref{app:t-data}.
It gives a sixth-root scalar action and four matrices into which we can
substitute commuting sign matrices. The same construction on
$\F_{127}$ gives periodic T-matrices of order $127$.
Sixteen of the listed families follow by combining this construction
with Spence's classical recurrence for the source matrices. They are
special cases of a uniform prime-power theorem. The remaining family
uses classical tripling of a sixth-root source. The appendices contain
the finite inputs, expanded calculations and verification programs.

\section{The common coefficient construction}\label{sec:construction-main}\label{sec:design}

\subsection{The finite T-matrix ingredient}\label{sec:finite-main}

Let $e_0,e_1,e_2,e_3$ be the standard basis of $\mathbb Z^4$.
We use a function
\[
 b:\F_p\longrightarrow\{\pm e_0,\pm e_1,\pm e_2,\pm e_3\},
 \qquad p\in\{631,127\},
\]
whose coordinates satisfy
\begin{equation}\label{eq:T-main}
 \sum_{j=0}^3\sum_{x\in\F_p}b_j(x)b_j(x+s)=p\delta_{s,0}.
\end{equation}
Appendix~\ref{app:t-data} specifies both functions by short orbit tables
and proves this identity by integer calculation at every shift.
The four coordinate functions have disjoint supports covering $\F_p$,
so their circulants are periodic T-matrices. In particular this gives
the new periodic T-matrices of order $127$, as well as the length-$631$
input used for the Hadamard orders below.

We now derive the coefficient design from this correlation identity.

\subsection{Circulants and reversal}
Let $G$ be a finite abelian group, written additively. For a function
$f\colon G\to\mathbb R$, define its circulant matrix $L_f$ by
\[
 (L_f)_{u,v}=f(v-u)\qquad(u,v\in G).
\]
For $G=\mathbb Z/w\mathbb Z$ we also write $\Circ(f)=L_f$.
Define $f^-(x)=f(-x)$ and the convolution
$(f*g)(z)=\sum_{x\in G}f(x)g(z-x)$.
Computing the entries of the matrix products gives
\[
 L_f^{\mathsf T}=L_{f^-},\qquad
 L_fL_g=L_{f*g}=L_gL_f,
\]
since $(L_fL_g)_{u,v}=\sum_x f(x)g(v-u-x)$, and substituting
$x\mapsto v-u-x$ interchanges $f,g$.
The row Gram has entries
\begin{equation}\label{eq:circulant-gram}
 (L_fL_f^{\mathsf T})_{u,v}
 =\sum_{x\in G}f(x)f(x+v-u).
\end{equation}
In the matrix product, substitute $x=t-v$ and use commutativity of
multiplication in $\mathbb R$.

Fix any $t\in G$. Let $\mathcal J$ be the permutation matrix
$\mathcal J_{u,v}=\delta_{u+v,t}$. The permutation $u\mapsto t-u$ is its own inverse,
so $\mathcal J^{\mathsf T}=\mathcal J$ and $\mathcal J^2=I$. Moreover
\[
 (\mathcal JL_f\mathcal J)_{u,v}=f((t-v)-(t-u))=f(u-v),
 \qquad \mathcal JL_f\mathcal J=L_f^{\mathsf T}.
\]
For the length-$p$ constructions, take $G=\F_p$ additively and
$t=-1$. Thus $\mathcal J_{u,v}=1$ when $u+v=p-1$.

For four functions $f_0,f_1,f_2,f_3$ on the same group, set
$A=L_{f_0}, B=L_{f_1}, C=L_{f_2}, D=L_{f_3}$ and define
\begin{equation}\label{eq:GS}
 \GS(f)=\begin{pmatrix}
 A&B\mathcal J&C\mathcal J&D\mathcal J\\
 -B\mathcal J&A&-D^{\mathsf T}\mathcal J&C^{\mathsf T}\mathcal J\\
 -C\mathcal J&D^{\mathsf T}\mathcal J&A&-B^{\mathsf T}\mathcal J\\
 -D\mathcal J&-C^{\mathsf T}\mathcal J&B^{\mathsf T}\mathcal J&A
 \end{pmatrix}.
\end{equation}
Every block has order $|G|$.
The transpose of a circulant is again a circulant, so all of
$A,B,C,D,A^{\mathsf T},B^{\mathsf T},C^{\mathsf T},D^{\mathsf T}$ commute.
Using this and $\mathcal JX\mathcal J=X^{\mathsf T}$, each diagonal block of
$\GS(f)\GS(f)^{\mathsf T}$ is
$N=AA^{\mathsf T}+BB^{\mathsf T}+CC^{\mathsf T}+DD^{\mathsf T}$.
The off-diagonal blocks vanish by the same commutation identities;
Appendix~\ref{app:coefficient-expansions} lists all six expressions.
Thus
\begin{equation}\label{eq:GS-Gram}
 \GS(f)\GS(f)^{\mathsf T}
 =I_4\otimes\sum_{j=0}^3L_{f_j}L_{f_j}^{\mathsf T}.
\end{equation}
Here $A\otimes B$ is the Kronecker product, with entry
$A_{i,j}B_{u,v}$ at row $(i,u)$ and column $(j,v)$.
The product rule $(A\otimes B)(C\otimes D)=AC\otimes BD$ follows by
summing independently over the two middle indices.

Taking $f=b$ from Section~\ref{sec:finite-main}, equations
\eqref{eq:circulant-gram} and \eqref{eq:T-main} imply
$\sum_jL_{b_j}L_{b_j}^{\mathsf T}=pI_p$.
The four matrices $L_{b_j}$ have pairwise disjoint supports, and exactly
one of them is $1$ or $-1$ at each position: their entries there are the
four coordinates of the same $b(v-u)$.
These are the defining properties of \emph{periodic T-matrices},
so the construction gives such matrices for both $p=631$ and $p=127$.

\subsection{Four coefficient matrices with disjoint supports}
For $x=(x_0,x_1,x_2,x_3)^{\mathsf T}\in\mathbb R^4$ define
\[
 M(x)=\begin{pmatrix}
 x_0&-x_1&-x_2&-x_3\\
 x_1&x_0&x_3&-x_2\\
 x_2&-x_3&x_0&x_1\\
 x_3&x_2&-x_1&x_0
 \end{pmatrix}.
\]
Direct multiplication gives
$M(x)^{\mathsf T}M(x)=(\sum_jx_j^2)I_4$; the individual products are
listed in Appendix~\ref{app:coefficient-expansions}.
Set $f^x(u)=M(x)b(u)$, a vector of four functions on $\F_p$.
Then for every shift $s$,
\[
 \sum_u f^x(u)^{\mathsf T}f^x(u+s)
 =\sum_u b(u)^{\mathsf T}M(x)^{\mathsf T}M(x)b(u+s)
 =p\Bigl(\sum_jx_j^2\Bigr)\delta_{s,0}.
\]
By \eqref{eq:GS-Gram}, the matrix $\GS(f^x)$ therefore has Gram
$p(\sum_jx_j^2)I_{4p}$. It is linear in $x$, so define its four
coefficient matrices by
\[
 X_j=\GS(f^{e_j}),\qquad \GS(f^x)=\sum_{j=0}^3x_jX_j.
\]
Putting $x=e_j$ proves $X_jX_j^{\mathsf T}=pI_{4p}$. Putting
$x=e_i+e_j$ for $i\ne j$ and subtracting the two individual identities
proves
\begin{equation}\label{eq:X-identities}
 X_jX_j^{\mathsf T}=pI_{4p},\qquad
 X_iX_j^{\mathsf T}+X_jX_i^{\mathsf T}=0\quad(i\ne j).
\end{equation}
We must check the supports separately from the Gram identities. Since
$b(u)$ is a signed standard basis vector,
$f^x(u)$ is a signed column of $M(x)$. Every entry of every such column
is exactly one of $x_0,-x_0,\ldots,x_3,-x_3$. Every entry of
$\GS(f^x)$ is, by \eqref{eq:GS}, a signed entry of one of these vectors.
Consequently, at every position exactly one $X_j$ is nonzero, and
that entry is $1$ or $-1$. Their supports are therefore disjoint and
cover all matrix positions.

The Gram identities control inner products; the support partition
ensures that each final entry is a single signed entry from an input
matrix. The next proposition combines these two facts, reducing the
Hadamard condition to relations among the four inputs.

\begin{proposition}\label{prop:substitution}
Suppose $A_0,A_1,A_2,A_3$ are sign matrices of order $w$ satisfying
\[
 \sum_{j=0}^3A_jA_j^{\mathsf T}=4wI_w,\qquad
 A_iA_j^{\mathsf T}=A_jA_i^{\mathsf T}\quad(i\ne j).
\]
Then $H=\sum_{j=0}^3X_j\otimes A_j$ is a real Hadamard matrix of order
$4pw$, for either of the two values of $p$ above.
\end{proposition}
\begin{proof}
At each position of $H$ there is exactly one nonzero summand, the product
of a sign in an $X_j$ and a sign in $A_j$. Thus $H$ is a sign matrix.
In its Gram product, the two terms belonging to $i<j$ have sum
\[
 X_iX_j^{\mathsf T}\otimes A_iA_j^{\mathsf T}
 +X_jX_i^{\mathsf T}\otimes A_jA_i^{\mathsf T}
 =(X_iX_j^{\mathsf T}+X_jX_i^{\mathsf T})\otimes A_iA_j^{\mathsf T}=0.
\]
The diagonal terms sum to
$pI_{4p}\otimes\sum_jA_jA_j^{\mathsf T}=4pwI_{4pw}$.
This is the required Hadamard identity.
\end{proof}

\subsection{The same construction as restriction of scalars}\label{sec:group-algebra}
The Williamson and Spence source matrices used below are circulants on
finite abelian groups. We now express their construction as restriction
of scalars. For a finite abelian group $G$ of order $w$, let
$\Q[G]$ be the vector space with basis symbols $c_g$ for $g\in G$,
with multiplication $c_gc_h=c_{g+h}$ and identity $c_0$.
Extend this multiplication bilinearly. It is a commutative algebra.
Define the involution $c_g^*=c_{-g}$, extended $\Q$-linearly, and
$\tau(\sum_g a_gc_g)=a_0$.

Use the ordered basis $\beta_g=c_{-g}$, where an ordering of $G$ is fixed.
For $a=\sum_g a_gc_g$, let $\rho(a)$ be the matrix of multiplication
by $a$ in this basis. The coefficient of $\beta_u=c_{-u}$ in
$a\beta_v=\sum_g a_gc_{g-v}$ is $a_{v-u}$. Therefore
\begin{equation}\label{eq:regular-action}
 \rho(a)_{u,v}=a_{v-u},\quad
 \rho(ab)=\rho(a)\rho(b),\quad
 \rho(a^*)=\rho(a)^{\mathsf T}.
\end{equation}
The first identity proves the third; the second follows because the
composition of multiplication by $b$ and by $a$ is multiplication by
$ab$. The action is faithful, since multiplication by $a$ applied to
$c_0$ recovers $a$.
Its trace is $\Tr(\rho(a))=wa_0$, so $\tau$ is the normalized regular
trace. Moreover
\[
 \tau(\beta_u^*\beta_v)=\delta_{u,v}.
\]
Thus the trace metric in the chosen basis is $I_w$, with no change of
basis or rescaling.

Suppose $f_j=\sum_{g\in G}a_j(g)c_g$ satisfy
\[
 f_if_j^*=f_jf_i^*,\qquad
 \sum_{j=0}^3f_jf_j^*=4w c_0,\qquad a_j(g)\in\{1,-1\}.
\]
The matrix $S=\sum_jX_jf_j$ has order $4p$ over $\Q[G]$.
By \eqref{eq:X-identities}, the cancellation in
Proposition~\ref{prop:substitution} gives
$SS^*=4pwI_{4p}$, where the matrix involution transposes entries and
applies $*$ to each entry. Its entries are signed copies of the four
explicit elements $f_j$, by the support property of $X_j$.
Applying $\rho$ entrywise replaces them with the sign circulants
$\rho(f_j)$ and gives a rational matrix of order $4pw$ with Gram
$4pwI_{4pw}$. This is restriction of scalars from $\Q[G]$ to $\Q$.
The source has order $4p$ and Gram scale $4pw$. The algebra has
rational dimension $w$ and trace metric $I_w$. The source entries are
the signed group-algebra elements defined above.
For symmetric commuting sign circulants $A_j=L_{a_j}$ satisfying
$\sum_j A_jA_j^{\mathsf T}=4wI_w$, the multiplication and transpose
identities, together with faithfulness of $\rho$, give all three
hypotheses on $f_j$.

\subsection{Two sign matrices for sixth-root scalars}\label{sec:sign-pair}

For this subsection take $p=631$, although the argument also works for $127$.
Define the integer matrix
\[
 \Delta=\begin{pmatrix}
 0&1&1&1\\-1&0&1&-1\\-1&-1&0&1\\-1&1&-1&0
 \end{pmatrix},\qquad a(u)=\Delta b(u).
\]
Its transpose is $-\Delta$. Its columns have squared length $3$, and
their six pairwise dot products are $0$, giving
$\Delta^{\mathsf T}\Delta=3I_4$.
It follows from \eqref{eq:T-main} that
\[
 \sum_u a(u)^{\mathsf T}a(u+s)=3p\delta_{s,0}.
\]
Also, for every $s$,
\[
 \sum_u\bigl(a(u)^{\mathsf T}b(u+s)+b(u)^{\mathsf T}a(u+s)\bigr)
 =\sum_u b(u)^{\mathsf T}(\Delta^{\mathsf T}+\Delta)b(u+s)=0.
\]
Consequently the summed correlation of $a+t b$, for any real number $t$,
is $(3+t^2)p\delta_{s,0}$. Put
\[
 U=\GS(a),\qquad V=\GS(b),\qquad d=4p=2524.
\]
Linearity of \eqref{eq:GS} gives $\GS(a+t b)=U+tV$.
Equation~\eqref{eq:GS-Gram}, first with $a$, then with $b$, and then with
$a+b$, proves respectively
\[
 UU^{\mathsf T}=3pI_d,\qquad VV^{\mathsf T}=pI_d,\qquad
 UV^{\mathsf T}+VU^{\mathsf T}=0.
\]
At each residue $u$, the vector $b(u)$ is a signed column of $I_4$,
and $a(u)$ is the same signed column of $\Delta$.
That column of $\Delta$ is zero in precisely the coordinate occupied by
$b(u)$ and is a sign in its other three coordinates.
Thus $a_i(u)$ and $b_i(u)$ have complementary supports, and each nonzero
entry is a sign. Since the block layout of $\GS$ acts on $a$ and $b$
in exactly the same positions, the same assertion holds entrywise for
$U,V$. Therefore
\[
 P=U-V,\qquad Q=U+V
\]
are both sign matrices. Expanding their products yields
\begin{equation}\label{eq:frame}
 \begin{split}
 PP^{\mathsf T}=QQ^{\mathsf T}
 &=UU^{\mathsf T}+VV^{\mathsf T}=4pI_d=dI_d,\\
 PQ^{\mathsf T}+QP^{\mathsf T}
 &=2(UU^{\mathsf T}-VV^{\mathsf T})=4pI_d=dI_d.
 \end{split}
\end{equation}
We will use these three identities for $P,Q$ in the scalar action.
The matrices themselves are given explicitly above.

\section{Restriction of scalars and a sixth-root example}
\label{sec:scalar-overview}

Restriction of scalars preserves a Gram identity with its trace metric.
Let $K$ be a finite-dimensional commutative $\Q$-algebra with an
involution, and choose a $\Q$-linear functional $\tau$ satisfying
$\tau(\bar z)=\tau(z)$. In a basis $\beta_0,\ldots,\beta_{m-1}$, let $\rho(z)$ represent
multiplication by $z$ and put $G_{ab}=\tau(\bar\beta_a\beta_b)$.
If $G$ is invertible, then
\[
 \rho(\bar z)=G^{-1}\rho(z)^{\mathsf T}G.
\]
Consequently, a matrix $N$ with $NN^*=wI_n$ for $w\in\Q$ gives a rational matrix
$X=(\rho(N_{ij}))$ of order $mn$ satisfying
\[
 X(I_n\otimes G^{-1})X^{\mathsf T}
       =w(I_n\otimes G^{-1}).
\]
The dimension has increased, while the Gram scale remains $w$.
The trace metric must therefore be carried through the construction.
Lemma~\ref{lem:trace-restriction} in Appendix~\ref{app:scalar-details}
proves these identities and explains their compatibility with successive
restrictions, including products of fields and nonidentity incoming forms.

To obtain a Hadamard matrix, we need a compatible representation and a
separate condition on the final entries.
\begin{proposition}\label{prop:scalar-frame-overview}
Let $n,d$ be positive integers and let
$\rho:K\longrightarrow M_d(\Q)$ be a unital $\Q$-algebra homomorphism
with $\rho(\bar z)=\rho(z)^{\mathsf T}$. Suppose that
$N\in K^{n\times n}$ and $F\in\Q^{d\times d}$ satisfy
$NN^*=wI_n$ and $FF^{\mathsf T}=cI_d$ for $w,c\in\Q$.
Form the block matrix
$H_{ij}=\rho(N_{ij})F$. Then
\[
 HH^{\mathsf T}=cwI_{dn}.
\]
If every entry of these blocks is a sign and $cw=dn$, then $H$ is a
real Hadamard matrix of order $dn$.
\end{proposition}
\begin{proof}
The $(i,j)$ block of the Gram matrix is
\[
 \sum_k\rho(N_{ik})FF^{\mathsf T}\rho(N_{jk})^{\mathsf T}
 =c\rho\!\left(\sum_kN_{ik}\overline{N_{jk}}\right)
 =cw\delta_{ij}I_d.
\]
The other two hypotheses give the sign entries and the required scale.
\end{proof}

The matrices $P,Q$ above give a concrete example. Put $d=2524$ and
\[
 \xi=\sqrt{-3}=\mathrm i\sqrt3,\qquad \zeta=\frac{1+\xi}{2},\qquad
 K=\Q(\zeta),\qquad R=\frac1d QP^{\mathsf T}.
\]
The frame identities \eqref{eq:frame} imply
\[
 RR^{\mathsf T}=I_d,\qquad R+R^{\mathsf T}=I_d,\qquad
 R^2-R+I_d=0,\qquad RP=Q.
\]
Since $t^2-t+1$ is irreducible over $\Q$, these relations define the
faithful representation
\[
 \rho(a+b\zeta)=aI_d+bR,\qquad
 \rho(\bar z)=\rho(z)^{\mathsf T}.
\]
Here $[K:\Q]=2$, whereas $\Q^d$ has dimension $1262$ over $K$.
The identity metric in these coordinates comes from a Hermitian form:
with $S=2R-I_d$, set
\[
 h(u,v)=\frac{u^{\mathsf T}v}{2}
           -\frac{u^{\mathsf T}Sv}{6}\,\xi,
 \qquad \Tr_{K/\Q}h(u,v)=u^{\mathsf T}v.
\]
Appendix~\ref{app:scalar-details} proves the representation and form
identities, and compares this realization with the regular representation
in the basis $(1,\zeta)$.

The four scalars $1,\zeta,-1,-\zeta$ give sign blocks
$P,Q,-P,-Q$ when their representations are multiplied by $P$. In particular, take
\[
 M=\begin{pmatrix}-1&\zeta&\zeta\\
                   \zeta&-1&\zeta\\
                   \zeta&\zeta&-1\end{pmatrix},\qquad
 H=\begin{pmatrix}-P&Q&Q\\Q&-P&Q\\Q&Q&-P\end{pmatrix}.
\]
The relation $\zeta+\bar\zeta=1$ gives $MM^*=3I_3$.
Proposition~\ref{prop:scalar-frame-overview}, with $F=P$ and $c=d$,
therefore gives $HH^{\mathsf T}=7572I_{7572}$.
More generally, any order-$n$ source with entries in
$\{1,\zeta,-1,-\zeta\}$ and Gram $nI_n$ gives a Hadamard matrix of
order $2524n$. The restriction to this four-element alphabet matters:
$\rho(\zeta^2)P=Q-P$ has zeros and entries of absolute value $2$,
as shown in Appendix~\ref{app:scalar-details}.

The next three sections apply the length-$631$ construction to finite
commuting quadruples, Spence's recurrence and sixth-root tripling. These
give the individual orders and the two family constructions. We then
turn to the paired construction, which uses a different coefficient
design and also requires a conference matrix.

\section{Finite commuting sources}\label{sec:commuting-main}

Set $p=631$ in Proposition~\ref{prop:substitution}. For symmetric,
pairwise commuting sign matrices of order $w$, its hypotheses reduce to
\[
 \sum_{j=0}^3 A_j^2=4wI_w.
\]
The classical Williamson inputs in the Sage table~\cite{sage} give the
thirteen widths
\[
 w\in\{3,7,9,13,17,23,29,31,37,39,43,51,61\}.
\]
The published near-Williamson inputs~\cite{near-williamson}, together
with the Williamson quadruple of order $69$~\cite{williamson69}, give
twelve more:
\[
 w\in\{47,53,59,67,69,73,79,93,97,103,109,127\}.
\]
For these inputs the first matrix may be a symmetric back-circulant,
obtained by multiplying a circulant by the reversal matrix; the other
three are symmetric circulants. Their symmetry and
commutation, and the summed cyclic correlations, are checked in
Appendix~\ref{app:commuting-details}. Substitution gives the twenty-five
distinct new orders $2524w$ in Theorem~\ref{thm:main}. The first of
these, $7572$, also has the sixth-root construction above.

The scalar interpretation keeps the full algebra
$\mathcal A=\Q[A_0,A_1,A_2,A_3]$ and its action on $\Q^w$.
In the noncyclic cases it is a product of totally real fields, acting
with the module multiplicities recorded in
Appendix~\ref{app:commuting-details}. All field factors and
multiplicities enter the normalized trace. If the columns of $B$ form
the chosen rational basis adapted to the field decomposition, the
transported Euclidean metric is $B^{\mathsf T}B$. Returning to the
original basis recovers the sign matrices used in the substitution. The appendix includes the field degrees, multiplicities
and rational reconstruction.

\section{Infinite families from Spence's recurrence}\label{sec:spence-main}

The length-$631$ construction combines with classical Turyn starters and
Spence's recurrence to give a uniform existence theorem. This accounts
for sixteen of the seventeen families in Theorem~\ref{thm:main}.

\begin{theorem}\label{thm:uniform-spence-main}
For every prime power $q\equiv1\pmod4$ and every integer $r\geq0$,
there is a real Hadamard matrix of order
\[
 1262(q+1)q^r.
\]
\end{theorem}
\begin{proof}
Put $w_0=(q+1)/2$. Turyn's construction~\cite{turyn1972} gives
symmetric commuting circulants $R+I,R-I,S,S$ of order $w_0$, with sign
entries and $R^2+S^2=qI$; see
\cite[Theorem~2 and Lemma~1, p.~352]{seberry-balonin}.
Starting with
\[
 D_0=E_0=S,\qquad F_0=R+I,\qquad G_0=R-I,
\]
we have
\[
 (D_0-E_0)^2+(F_0-G_0)^2=4I,\qquad
 (D_0+E_0)^2+(F_0+G_0)^2=4qI.
\]

Let $\chi_q$ be the quadratic character on $\F_q$, extended by zero
at zero, and put $(K_q)_{x,y}=\chi_q(y-x)$. Let $J_q$ be the all-one matrix. Since $q\equiv1\pmod4$, the Paley
identities are
\[
 K_q^{\mathsf T}=K_q,\quad K_q^2=qI_q-J_q,\quad
 K_qJ_q=J_qK_q=0,\quad J_q^2=qJ_q.
\]
The diagonal of $K_q$ is zero and its other entries are signs.
The character-sum proof and explicit finite-field conventions are in
Appendix~\ref{app:spence-details}.

Spence's recurrence~\cite[Theorem~4, p.~254]{spence} replaces each
ordered pair $(U,V)$ by
\begin{equation}\label{eq:spence-main-step}
 \begin{split}
 U'&=\tfrac12(U-V)\otimes J_q+
       \tfrac12(U+V)\otimes(K_q+I_q),\\
 V'&=\tfrac12(U-V)\otimes J_q+
       \tfrac12(U+V)\otimes(K_q-I_q).
 \end{split}
\end{equation}
Apply this to $(D_r,E_r)$ and $(F_r,G_r)$ at each step. The half-sum
and half-difference have disjoint entry supports. Both $K_q+I_q$ and
$K_q-I_q$ have sign entries, so the new entries are signs. Symmetry and
commutativity are preserved because the old matrices commute and the second factors lie in the commutative algebra
generated by $I_q,J_q,K_q$.

To track the norm, write
\[
 M_r=(D_r-E_r)^2+(F_r-G_r)^2,\qquad
 N_r=(D_r+E_r)^2+(F_r+G_r)^2.
\]
Adding and subtracting the two lines of \eqref{eq:spence-main-step}
gives
\[
 U'-V'=(U+V)\otimes I_q,\qquad
 U'+V'=(U-V)\otimes J_q+(U+V)\otimes K_q.
\]
The mixed terms in the square of the second expression vanish. Hence
\[
 M_{r+1}=N_r\otimes I_q,\qquad
 N_{r+1}=qN_r\otimes I_q+(qM_r-N_r)\otimes J_q.
\]
The term involving the all-one matrix explains why the summed Williamson
norm alone does not suffice. We need separate identities for the sums
and differences in each pair: their initial scales make that term vanish,
and the recurrence preserves the relation. Consequently the component
width and the summed Gram scale grow by the same factor at every step.

From $M_0=4I$ and $N_0=4qI$, induction gives
$M_r=4q^rI$ and $N_r=4q^{r+1}I$. Thus, with $w_r=w_0q^r$,
\[
 D_rD_r^{\mathsf T}+E_rE_r^{\mathsf T}
 +F_rF_r^{\mathsf T}+G_rG_r^{\mathsf T}
 =\tfrac12(M_r+N_r)=4w_rI.
\]
The four matrices therefore satisfy the hypotheses of
Proposition~\ref{prop:substitution}, which gives order
$2524w_r=1262(q+1)q^r$.
\end{proof}

The sixteen Spence families in Theorem~\ref{thm:main} use
\[
 q\in\{5,13,17,25,61,73,101,109,
       121,137,157,181,193,233,10301,30757\}.
\]
Except at $q=109$, we start each sequence at its new initial order.
The order $138820$ at $q=109,r=0$ is known, so that family starts at
$138820\cdot109^{r+1}=15131380\cdot109^r$.
These sixteen specializations and the cubic family are the seventeen
sequences counted in the main theorem; the uniform theorem is not
counted separately.

For example, $q=13$ starts with source width $7$ and Hadamard order
$17668$. One recurrence step gives width $91$ and order $229684$;
the same length-$631$ coefficient design is used at both stages.

Each sequence contains infinitely many orders outside the other sixteen.
For sequences $a p^{er}$ and $b\ell^{fs}$ with distinct primes
$p,\ell$, comparison of their $p$- and $\ell$-valuations fixes $r,s$,
so they have at most one common term. The only repeated growth prime is $5$, in the multipliers $5$ and $25$. Their initial terms have quotient
$32812/7572=13/3$, so those two sequences are disjoint. Some families
nevertheless share an initial order; for example,
$295308=32812\cdot3^2$.

Appendix~\ref{app:spence-details} gives the explicit starters,
finite-field arithmetic and full recurrence calculations. Its listed
starters may be used in place of Turyn's source, since they satisfy the
same strong norm identities. The source group is $C_{w_0}\times(\F_q,+)^r$; for $q=p^e$, each additive field
factor is $(C_p)^e$. In particular the field-of-order-$25$ construction
uses two coordinates modulo $5$, not one coordinate modulo $25$.
The group-algebra interpretation and normalized trace are those of
Section~\ref{sec:group-algebra}.

Computing the first recurrence step at $q=157,193,233$ gives the new
orders $31305172$, $47251804$ and $68806764$.
The same computation at $q=25,73,181$ gives the known orders $820300$,
$6817324$ and $41572804$. The first-step coefficient rows at
$q=10301,30757$ were not computed, so we omit those first-step orders
from the finite inventory. Existence at every step follows from the
theorem. Appendix~\ref{app:extended-spence-integer} contains the
independent integer checks. Section~\ref{sec:verification-main}
describes which results also have Lean proofs.

\section{The cubic family}\label{sec:cubic-main}

The remaining family comes from classical sixth-root tripling
\cite{unreal}. We start with sign matrices $A_0,B_0$ of order $13$ such
that
\[
 A_0B_0^{\mathsf T}=B_0A_0^{\mathsf T},\qquad
 A_0A_0^{\mathsf T}+3B_0B_0^{\mathsf T}=52I_{13}.
\]
The explicit rows and their finite verification are given in
Appendix~\ref{app:cubic-details}.

More generally, suppose $A,B$ are sign matrices of order $n$ satisfying
$AB^{\mathsf T}=BA^{\mathsf T}$ and
$AA^{\mathsf T}+3BB^{\mathsf T}=4nI_n$. Let $J_3$ be the all-one
matrix of order $3$ and put
\[
 C=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix},
 \qquad A'=B\otimes J_3,\qquad
 B'=A\otimes I_3+B\otimes C.
\]
The diagonal and off-diagonal supports in $B'$ are disjoint, so both
new matrices are sign matrices. The identities
$C^{\mathsf T}=-C$, $CC^{\mathsf T}=3I_3-J_3$ and $CJ_3=J_3C=0$
give
\[
 A'B'^{\mathsf T}=B'A'^{\mathsf T},\qquad
 A'A'^{\mathsf T}+3B'B'^{\mathsf T}
 =3(AA^{\mathsf T}+3BB^{\mathsf T})\otimes I_3
 =12nI_{3n}.
\]
Thus iteration gives sign pairs $A_r,B_r$ of order $n_r=13\cdot3^r$
with the same two identities. The quadruple $(A_r,B_r,B_r,B_r)$
therefore satisfies Proposition~\ref{prop:substitution}, giving Hadamard
matrices of order
\[
 2524n_r=32812\cdot3^r,\qquad r\geq0.
\]

There is also a sixth-root realization, which will matter for the
matrix comparison below. With $\xi,\zeta,\rho,P$ as in
Section~\ref{sec:scalar-overview}, define
\begin{equation}\label{eq:cubic-representative-main}
 N_r=\zeta^{-1}\frac{A_r+\xi B_r}{2},\qquad
 H^{(r)}=\rho(N_r)(I_{n_r}\otimes P).
\end{equation}
The two pair identities give $N_rN_r^*=n_rI_{n_r}$, and its entries lie
in $\{1,\zeta,-1,-\zeta\}$, so the scalar-frame proposition gives the
same orders. Appendix~\ref{app:cubic-details} proves these assertions
and the tripling identities in full. The sixth-root and real
quadruple constructions need not give identical labelled matrices.

\section{The paired-design construction}\label{sec:paired-main}

A different coefficient design gives twelve further new orders.
Call a real Hadamard matrix \emph{paired} if its rows and columns can
be partitioned into pairs so that every resulting $2\times2$ block is
Hadamard. The row and column partitions may differ, and the blocks may
have either determinant sign. Kline's paired-transfer theorem
\cite[Theorem~1]{kline-paired} constructs a Hadamard matrix of order
$8m$ from a paired Hadamard matrix of order $2(m-1)$ and a symmetric
or skew conference matrix of order $m+1$, for odd $m\geq3$.
The quaternary-input case is Miyamoto's earlier
construction; this extension allows both determinant signs.

We use an order-$20$ coefficient design $E_0,E_1,E_2,E_3$ whose
disjoint signed supports cover all positions and satisfy
\[
 E_jE_j^{\mathsf T}=5I_{20},\qquad
 E_iE_j^{\mathsf T}+E_jE_i^{\mathsf T}=0\quad(i\ne j).
\]
It is obtained from the length-five T-rows in
Appendix~\ref{app:paired-details}. The appendix gives row and column
pairings with the following property: in every paired coefficient
block the product of signs is $-1$, and, after identifying the first
two variables, each variable occurs an even number of times.

Let $A_0,A_1,A_2,A_3$ be a Williamson-type quadruple of order $w$,
meaning sign matrices satisfying the norm and pairwise relations of
Proposition~\ref{prop:substitution}. If $A_0=A_1$, then
\[
 F=\sum_{j=0}^3 E_j\otimes A_j,
 \qquad FF^{\mathsf T}=20wI_{20w}.
\]
The Gram proof is the same cancellation as in
Proposition~\ref{prop:substitution}. Pair rows and columns using the
coefficient pairings, with the internal indices fixed. Each resulting
sign block has four-entry product $-1$, because the substituted
variables occur to even powers. Its rows are therefore orthogonal,
so $F$ is paired.

Turyn's repeated-member inputs have width $w=(p+1)/2$ for prime
powers $p\equiv1\pmod4$~\cite{turyn1972}. Take $m=10w+1$.
The fifteen choices in Table~\ref{tab:paired-main} have prime $m$
congruent to $3$ modulo $4$, so Paley supplies a skew conference matrix
of order $m+1$. Since $20w=2(m-1)$, the transfer theorem gives the
listed orders. For example, $p=653$ gives $w=327$, $m=3271$ and
order $26168$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{r|r|r|r|l}
$p$&$w$&$m$&$8m$&Status\\\hline
653&327&3271&26168&\text{New}\\
673&337&3371&26968&\text{New}\\
1069&535&5351&42808&\text{New}\\
1117&559&5591&44728&\text{New}\\
1373&687&6871&54968&\text{Known}\\
1381&691&6911&55288&\text{New}\\
1657&829&8291&66328&\text{New}\\
1877&939&9391&75128&\text{New}\\
2017&1009&10091&80728&\text{New}\\
2053&1027&10271&82168&\text{New}\\
2153&1077&10771&86168&\text{New}\\
2213&1107&11071&88568&\text{Known}\\
2281&1141&11411&91288&\text{New}\\
2293&1147&11471&91768&\text{New}\\
2297&1149&11491&91928&\text{Known}\\
\end{tabular}
\caption{The fifteen paired-design constructions.}
\label{tab:paired-main}
\end{table}

Appendix~\ref{app:paired-details} gives the coefficient rows and
pairings, all finite-field recipes, and the integer checks. The
conference condition is a separate hypothesis: the repeated-member
inputs alone do not give an unconditional infinite family of final
orders.

\section{Completion and comparison with known orders}\label{sec:comparison-main}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:commuting-main} gives twenty-five new orders.
The cubic family gives one further order, $295308$; its preceding
member $98436$ is already among those twenty-five.
The Spence recurrences give eleven more new finite orders. Eight of
these orders and their parameters are listed in
Appendix~\ref{app:comparisons}; the other three are
$31305172$, $47251804$ and $68806764$ from
Section~\ref{sec:spence-main}.
The twelve new paired-design orders in Table~\ref{tab:paired-main}
complete the list, since $25+1+11+12=49$ and these sets of orders are
disjoint. The sixteen Spence specializations and the cubic recurrence
give all seventeen families.
\end{proof}

The individually checked examples include thirty-seven known orders,
bringing the finite total to eighty-six distinct orders.
Appendix~\ref{app:comparisons} lists the earlier construction at each
known order and gives its parameters. The known orders include members
of the infinite families: for example, the cubic family gives the Paley order $885924$, and the $q=121$ Spence family gives the Paley
order $18629644$ at its first expansion.

The paired method also constructs order $41368$, which Pender had
already claimed~\cite[p.~79; PDF p.~94]{pender}. We exclude it from
the new-order list. We have not recovered Pender's matrix or its
parameters, so equality or Hadamard equivalence with our matrix remains
unresolved.

Order existence and matrix equivalence are separate questions. Two
Hadamard matrices are equivalent if independent row and column
permutations and sign changes transform one into the other. At order
$885924$ we can prove a distinction for the sixth-root matrix
$H^{(3)}$ in \eqref{eq:cubic-representative-main}:
\begin{proposition}\label{prop:inequivalence-main}
The matrix $H^{(3)}$ has rank $246090$ over $\F_3$.
Every skew Hadamard matrix of order $885924$ has rank $442962$
over $\F_3$. Thus $H^{(3)}$ is inequivalent to the standard Paley I
matrix with prime parameter $885923$.
\end{proposition}
\begin{proof}[Proof outline]
Hadamard equivalence preserves rank over $\F_3$.
The scalar action reduces the rank of $H^{(3)}$ to $1262$ times the
rank of a $702\times702$ matrix, whose exact rank is $195$.
For a skew Hadamard matrix of order $h$ divisible by $3$, the
identities $KK^{\mathsf T}=hI_h$ and $K+K^{\mathsf T}=2I_h$ give
matching upper and lower rank bounds of $h/2$.
Appendix~\ref{app:comparisons} gives the full proof and the finite
rank calculation.
\end{proof}
At the other thirty-six known orders, equivalence with earlier
matrices remains unsettled. The three paired-design comparisons in the
appendix distinguish the normalized labelled matrices, without proving
Hadamard inequivalence.

\section{Verification and availability}\label{sec:verification-main}

The public repository~\cite{butson-towers} contains the finite inputs,
reconstruction programs and independent integer checks. The appendices
give the finite data, expanded calculations and verification programs.
The source identities allow the largest matrices to be verified without
storing them in full.

Lean proofs in the repository cover the 49 orders and seventeen families
of Theorem~\ref{thm:main}, the 37 known orders in the comparison table,
and the uniform prime-power construction. For the additional Spence
and paired-design orders, the formal proof uses a quadratic-character
model of the starter. The printed representatives have their own integer
checks. For the inequivalence result at order $885924$, Lean verifies
the two representative matrices and their different ranks over $\F_3$.
Appendix~\ref{app:verification-details}
records the precise formalization scope, software versions and
reproduction instructions.

\paragraph{Computational assistance.}
The author proposed the scalar-reduction viewpoint and projective-flatness
formulation. The search implementation, computations, cross-checks and
initial draft were developed with OpenAI Codex and its automated agents.

\clearpage
\appendix
\section{Finite T-matrices and coefficient calculations}\label{app:t-data}

\subsection{Two finite correlation identities}\label{sec:finite}

Let $e_0,e_1,e_2,e_3$ be the standard column vectors of $\mathbb Z^4$.
Define the permutation matrix $\Pi$ by
\[
 \Pi e_0=e_0,\quad \Pi e_1=e_2,\quad
 \Pi e_2=e_3,\quad \Pi e_3=e_1,
 \qquad
 \Pi=\begin{pmatrix}1&0&0&0\\0&0&0&1\\0&1&0&0\\0&0&1&0\end{pmatrix}.
\]
Thus $\Pi^3=I_4$ and $\Pi^{\mathsf T}\Pi=I_4$.
We specify two functions
\[
 b\colon\F_p\longrightarrow\{e_0,-e_0,e_1,-e_1,e_2,-e_2,e_3,-e_3\},
 \qquad p\in\{631,127\}.
\]
Write the four integer-valued coordinate functions of $b$ as
$b_0,b_1,b_2,b_3$, so that $b(x)=\sum_{j=0}^3b_j(x)e_j$.

For $p=631$ put $\mu=458$ and $m=21$; for $p=127$ put $\mu=22$ and
$m=9$. To verify the order, we compute $\mu^m$ and $\mu^{m/\ell}$
for each prime divisor $\ell$ of $m$. The powers in the table are reduced
modulo $p$; a dash marks $\ell\nmid m$.
\[
\begin{array}{c|c|ccc}
p&m&\mu^m&\mu^{m/3}&\mu^{m/7}\\\hline
631&21&1&587&269\\
127&9&1&107&\text{---}
\end{array}
\]
Indeed, a proper divisor of $21$ divides $7$ or $3$, and a proper divisor
of $9$ divides $3$. None of the displayed smaller powers is $1$.
Both $631$ and $127$ are prime, as trial division by the primes up to
their square roots shows. The program below includes these divisions.

For $r\ne0$, write
$\mathcal O(r)=\{r,\mu r,\ldots,\mu^{m-1}r\}$.
These sets partition $\F_p\setminus\{0\}$. Each has $m$ elements:
$\mu^kr=\mu^\ell r$ implies $\mu^{k-\ell}=1$.
The next two tables give one representative $r$ from each orbit and
its value $b(r)$; the row $r=0$ specifies $b(0)$. The remaining values
of $b$ are defined by
\begin{equation}\label{eq:b-extension}
 b(\mu^k r)=\Pi^k b(r)\quad(0\leq k<m),\qquad b(0)=e_0.
\end{equation}
This rule is well defined: the representative sets are disjoint, and
$\Pi^m=I_4$ because $3\mid m$.

\begin{center}\small
\begin{tabular}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
\multicolumn{8}{c}{$p=631$}\\
$r$&$b(r)$&$r$&$b(r)$&$r$&$b(r)$&$r$&$b(r)$\\\hline
$0$&$e_{0}$&$1$&$e_{0}$&$2$&$-e_{2}$&$3$&$e_{2}$\\
$4$&$e_{2}$&$5$&$e_{0}$&$6$&$-e_{3}$&$7$&$e_{0}$\\
$8$&$-e_{3}$&$9$&$e_{1}$&$10$&$-e_{1}$&$12$&$e_{0}$\\
$13$&$-e_{0}$&$14$&$e_{1}$&$17$&$e_{3}$&$18$&$-e_{0}$\\
$20$&$e_{2}$&$23$&$e_{1}$&$24$&$e_{0}$&$25$&$-e_{0}$\\
$26$&$-e_{0}$&$27$&$e_{2}$&$28$&$-e_{1}$&$35$&$e_{2}$\\
$36$&$-e_{3}$&$46$&$-e_{1}$&$50$&$-e_{1}$&$52$&$-e_{2}$\\
$56$&$e_{3}$&$70$&$e_{1}$&$140$&$-e_{3}$&&\\
\end{tabular}\end{center}

\begin{center}\small
\begin{tabular}{rr@{\quad}rr@{\quad}rr@{\quad}rr}
\multicolumn{8}{c}{$p=127$}\\
$r$&$b(r)$&$r$&$b(r)$&$r$&$b(r)$&$r$&$b(r)$\\\hline
$0$&$e_{0}$&$1$&$e_{0}$&$2$&$e_{2}$&$3$&$e_{0}$\\
$4$&$-e_{0}$&$5$&$e_{3}$&$8$&$e_{1}$&$10$&$-e_{1}$\\
$11$&$e_{3}$&$13$&$-e_{0}$&$16$&$e_{0}$&$20$&$-e_{1}$\\
$23$&$-e_{2}$&$33$&$e_{2}$&$39$&$-e_{1}$&&\\
\end{tabular}\end{center}

For $s\in\F_p$, define the integer
\begin{equation}\label{eq:c-def}
 c(s)=\sum_{x\in\F_p} b(x)^{\mathsf T}b(x+s)
     =\sum_{j=0}^3\sum_{x\in\F_p}b_j(x)b_j(x+s).
\end{equation}
Substituting $x=\mu y$ and using \eqref{eq:b-extension} gives
\[
 c(\mu s)=\sum_y (\Pi b(y))^{\mathsf T}\Pi b(y+s)=c(s).
\]
Also $c(-s)=c(s)$, by replacing $x$ with $x+s$ and transposing a scalar.
Since $m$ is odd, $-1\notin\langle\mu\rangle$. The subgroup
$\langle\mu,-1\rangle$ therefore has $2m$ elements, and its multiplication
orbits on nonzero shifts have $2m$ elements each.
It suffices to calculate $c(s)$ on the $15$ or $7$ representatives below.

For each such $s$, let $P_s$ count the residues $x$ for which
$b(x)=b(x+s)$, and let $N_s$ count those for which $b(x)=-b(x+s)$.
The dot product of two signed standard basis vectors is $1$ in the first
case, $-1$ in the second case, and $0$ in all other cases.
Thus $c(s)=P_s-N_s$. The counts on the shift representatives are:
\[
\begin{array}{c|rrrrrrrrrrrrrrr}
p=631:\ s&1&2&3&5&6&7&9&13&14&17&18&25&26&27&35\\\hline
P_s&76&78&87&85&78&73&85&83&86&79&73&88&73&81&69\\
N_s&76&78&87&85&78&73&85&83&86&79&73&88&73&81&69
\end{array}
\]
\[
\begin{array}{c|rrrrrrr}
p=127:\ s&1&2&3&4&5&8&10\\\hline
P_s&15&18&20&18&16&12&17\\
N_s&15&18&20&18&16&12&17
\end{array}
\]
Every summand in $c(0)$ is $1$, so $c(0)=p$. This proves
\begin{equation}\label{eq:T}
 c(s)=p\delta_{s,0}\qquad(s\in\F_p).
\end{equation}
The integer program below reconstructs both functions from the tables
and checks every shift. It uses only the printed data, independently
of the search that produced them.

\subsection{Expanded coefficient calculations}\label{app:coefficient-expansions}

Use the circulants and reversal from Section~\ref{sec:design}.
The six upper off-diagonal blocks of the Goethals--Seidel Gram, in row order, are
\[
\begin{array}{c|l}
(0,1)&(BA-AB)\mathcal J+DC-CD\\
(0,2)&(CA-AC)\mathcal J+BD-DB\\
(0,3)&(DA-AD)\mathcal J+CB-BC\\
(1,2)&(AD^{\mathsf T}-D^{\mathsf T}A)\mathcal J+BC^{\mathsf T}-C^{\mathsf T}B\\
(1,3)&(C^{\mathsf T}A-AC^{\mathsf T})\mathcal J+BD^{\mathsf T}-D^{\mathsf T}B\\
(2,3)&(AB^{\mathsf T}-B^{\mathsf T}A)\mathcal J+CD^{\mathsf T}-D^{\mathsf T}C
\end{array}
\]
All six vanish; the lower blocks are their transposes. This proves \eqref{eq:GS-Gram}.

For the matrix $M(x)$ in the same section, each column has squared length $\sum_jx_j^2$. The dot products of column
$0$ with columns $1,2,3$ are respectively
\[
 -x_0x_1+x_1x_0-x_2x_3+x_3x_2,\quad
 -x_0x_2+x_1x_3+x_2x_0-x_3x_1,\quad
 -x_0x_3-x_1x_2+x_2x_1+x_3x_0.
\]
Those of column pairs $(1,2),(1,3),(2,3)$ are
\[
 x_1x_2+x_0x_3-x_3x_0-x_2x_1,\quad
 x_1x_3-x_0x_2-x_3x_1+x_2x_0,\quad
 x_2x_3-x_3x_2+x_0x_1-x_1x_0.
\]
Thus $M(x)^{\mathsf T}M(x)=(\sum_jx_j^2)I_4$.

\subsection{Integer check for the two finite functions}\label{app:integer}

The following Python program checks \eqref{eq:T} using only the standard
library and the finite inputs below. In the input pairs $(r,t)$, the nonzero integer $t$
stands for $\operatorname{sign}(t)e_{|t|-1}$ at representative $r$.
This encodes the two tables in Section~\ref{sec:finite}. In the program,
\texttt{a} is a coordinate index in $\{0,1,2,3\}$, and \texttt{b[u]} is the four-entry
tuple representing $b(u)$. The inner loops in the final sum are exactly
the two finite sums in \eqref{eq:c-def}.
\begin{verbatim}
T = {
    631: (458, 21, [
        (0, 1), (1, 1), (2, -3), (3, 3), (4, 3), (5, 1),
        (6, -4), (7, 1), (8, -4), (9, 2), (10, -2), (12, 1),
        (13, -1), (14, 2), (17, 4), (18, -1), (20, 3), (23, 2),
        (24, 1), (25, -1), (26, -1), (27, 3), (28, -2), (35, 3),
        (36, -4), (46, -2), (50, -2), (52, -3), (56, 4), (70, 2),
        (140, -4),
    ]),
    127: (22, 9, [
        (0, 1), (1, 1), (2, 3), (3, 1), (4, -1), (5, 4),
        (8, 2), (10, -2), (11, 4), (13, -1), (16, 1), (20, -2),
        (23, -3), (33, 3), (39, -2),
    ]),
}

for p, (mu, m, data) in T.items():
    assert pow(mu, m, p) == 1
    assert all(pow(mu, k, p) != 1 for k in range(1, m))
    b = [None] * p
    b[0] = (1, 0, 0, 0)
    assert data[0] == (0, 1)
    for r, t in data[1:]:
        assert 0 < r < p and 1 <= abs(t) <= 4
        j, sign = abs(t)-1, (1 if t > 0 else -1)
        for k in range(m):
            u = (r * pow(mu, k, p)) % p
            assert b[u] is None
            a = 0 if j == 0 else 1 + (j-1+k) % 3
            b[u] = tuple(sign if i == a else 0 for i in range(4))
    assert all(v is not None and sum(z*z for z in v) == 1 for v in b)
    for s in range(p):
        c = sum(b[x][j] * b[(x+s) % p][j]
                for x in range(p) for j in range(4))
        assert c == (p if s == 0 else 0)
\end{verbatim}
The first assertions check the multiplier orders. In the orbit loop,
the check for an unassigned value proves that the listed orbits are
disjoint; the following assertion checks that they cover all residues.
The tuple formula implements $\Pi^k$.
The final loop checks the correlation at every shift, including zero,
without reducing the shifts to orbits.

The following trial-division function checks the two primes defining the
functions, the two primes identifying the known Paley orders in
Section~\ref{sec:conclusion}, and every prime character parameter used
in the recurrence:
\begin{verbatim}
def prime(n):
    if n < 2:
        return False
    d = 2
    while d*d <= n:
        if n % d == 0:
            return False
        d += 1
    return True
assert all(prime(n) for n in
           (5, 13, 17, 61, 101, 109, 127, 137, 631, 885923, 9314821))
\end{verbatim}
If an integer $n\geq2$ is composite, write $n=ab$ with $1<a\leq b$;
then $a^2\leq n$. Thus checking all integers $2\leq d\leq\sqrt n$
proves primality, which justifies the function. All operations above are
integer additions, products, divisions with remainder, and finite loops.
The repository file \texttt{scripts/verify\_manuscript\_data.py} combines these checks
with the thirteen cyclic quadruple checks, the twelve additional quadruple
checks, the eight strong starter checks and the order-$13$ pair check.
It also checks the paired-design inputs printed in
Appendix~\ref{app:paired-integer}, and the additional strong starters and
six finite Spence sources in Appendix~\ref{app:extended-spence-integer}.
It reconstructs the three triplings from that pair and performs
independent Gaussian elimination over $\F_3$ on
\eqref{eq:source351-mod3}, obtaining rank $195$. This check uses only
the Python standard library and the printed finite inputs.

\section{Trace metrics and the sixth-root action}\label{app:scalar-details}

\subsection{Restriction of scalars and the final entry condition}
\label{sec:restriction}

For matrices over an algebra with an involution, write
$N^*=\overline N^{\mathsf T}$, where the involution is denoted by
$z\mapsto\bar z$.
Here an involution is a $\Q$-linear map satisfying
$\overline{xy}=\bar x\bar y$ and $\overline{\bar x}=x$.
We write $J_m$ for the matrix of order $m$ all of whose entries are $1$.
The Kronecker product is indexed by pairs:
\[
 (X\otimes Y)_{(i,a),(j,b)}=X_{ij}Y_{ab}.
\]
In particular, $I_n\otimes G$ is the block diagonal matrix with $n$
copies of $G$.

\begin{lemma}[The metric under restriction of scalars]
\label{lem:trace-restriction}
Let $K$ be a commutative $\Q$-algebra of finite dimension $m$, with an
involution, and let $\tau:K\longrightarrow\Q$ be a $\Q$-linear map
satisfying $\tau(\bar z)=\tau(z)$. Choose a basis
$\beta_0,\ldots,\beta_{m-1}$ of $K$ over $\Q$. Define
\[
 G_{ab}=\tau(\overline{\beta_a}\beta_b),\qquad
 z\beta_b=\sum_{a=0}^{m-1}\rho(z)_{ab}\beta_a.
\]
Suppose that $G$ is invertible. Then
\begin{equation}\label{eq:trace-adjoint}
 \rho(z)^{\mathsf T}G=G\rho(\bar z),\qquad
 \rho(\bar z)G^{-1}=G^{-1}\rho(z)^{\mathsf T}.
\end{equation}
If $N\in K^{n\times n}$ satisfies $NN^*=wI_n$ for $w\in\Q$, the
rational block matrix $X=(\rho(N_{ij}))_{i,j=0}^{n-1}$, of order $mn$,
satisfies
\begin{equation}\label{eq:inverse-metric-gram}
 X(I_n\otimes G^{-1})X^{\mathsf T}
       =w(I_n\otimes G^{-1}).
\end{equation}
\end{lemma}

\begin{proof}
For $u=\sum_a x_a\beta_a$ and $v=\sum_b y_b\beta_b$, with rational
coordinate columns $x,y$, expansion of the two sums gives
\[
 x^{\mathsf T}Gy=\tau(\bar u v).
\]
The form is symmetric because
$\tau(\bar v u)=\tau(\overline{\bar v u})=\tau(\bar u v)$.
Multiplication by $z$ sends $x$ to $\rho(z)x$. Consequently
\[
 x^{\mathsf T}\rho(z)^{\mathsf T}Gy
 =\tau(\overline{zu}\,v)
 =\tau(\bar u\bar z v)
 =x^{\mathsf T}G\rho(\bar z)y.
\]
Taking $x$ and $y$ to be coordinate basis vectors proves the first
identity in \eqref{eq:trace-adjoint}. Multiplying it on the left and
right by $G^{-1}$ gives the second identity. This is why the inverse
metric occurs in the row Gram identity \eqref{eq:inverse-metric-gram}.

Multiplication in coordinates gives
$\rho(ab)=\rho(a)\rho(b)$, $\rho(a+b)=\rho(a)+\rho(b)$ and
$\rho(q)=qI_m$ for $q\in\Q$. Indeed, each equality follows by applying
both sides to the coordinates of each $\beta_b$.
Thus the $(i,j)$ block of the left side of
\eqref{eq:inverse-metric-gram} is
\begin{align*}
 \sum_k\rho(N_{ik})G^{-1}\rho(N_{jk})^{\mathsf T}
 &=\sum_k\rho(N_{ik})\rho(\overline{N_{jk}})G^{-1}\\
 &=\rho\!\left(\sum_k N_{ik}\overline{N_{jk}}\right)G^{-1}
 =w\delta_{ij}G^{-1}.
\end{align*}
Here $\delta_{ij}$ is $1$ when $i=j$ and $0$ otherwise. These are
exactly the blocks of the right side.
\end{proof}

For a number field $K\subset\mathbb C$ stable under complex
conjugation, one may take $\tau=\Tr_{K/\Q}$: the trace of the rational
linear map $x\mapsto zx$ gives its value at $z$. The same lemma applies
to products of number fields and to other explicitly specified trace
normalizations, provided that the displayed $G$ is invertible.

Successive restrictions agree with direct restriction in the product
basis. More precisely, let $\Q\subset K\subset L$ be finite field
extensions, all stable under complex conjugation, with bases
$(\beta_a)$ of $K/\Q$ and $(\gamma_b)$ of $L/K$.
Then $(\beta_a\gamma_b)_{b,a}$, ordered first by $b$ and then by $a$,
is a basis of $L/\Q$. If multiplication
by $z\in L$ has matrix $(c_{bd}(z))$ in the $K$-basis $(\gamma_b)$,
its rational matrix in this product basis has $(b,d)$ block
$\rho_K(c_{bd}(z))$. This follows by expanding
\[
 z\beta_a\gamma_d=\sum_b\beta_a c_{bd}(z)\gamma_b
\]
once more in the basis $(\beta_a)$.
Taking diagonal entries of the rational block matrix proves
\[
 \Tr_{L/\Q}(z)
 =\sum_b\Tr_{K/\Q}(c_{bb}(z))
 =\Tr_{K/\Q}\!\left(\Tr_{L/K}(z)\right).
\]
Applying this identity to $\overline{\beta_a\gamma_b}\,
\beta_c\gamma_d$ also identifies the trace metrics at the two stages.
For a square matrix $N$ with $NN^*=wI$ and $w\ne0$, the right inverse
$N^*/w$ is also its inverse, so $N^*N=wI$.
The column form lets us carry a Hermitian form through successive
restrictions. If an intermediate form is not the identity, we transfer its full
matrix. Given a Hermitian matrix $E=(E_{ij})\in M_n(L)$, use the $L/K$ basis
$(\gamma_b)$ above to define a matrix over $K$ by
\[
 \widehat E_{(i,b),(j,d)}
       =\Tr_{L/K}(\bar\gamma_b E_{ij}\gamma_d).
\]
For vectors $u_i=\sum_bx_{ib}\gamma_b$ and
$v_j=\sum_dy_{jd}\gamma_d$, expansion of the sums gives
\[
 x^*\widehat E y=\Tr_{L/K}(u^*Ev).
\]
Conjugation commutes with this trace: in the conjugate basis
$(\bar\gamma_b)$, the multiplication matrix of $\bar z$ is the
entrywise conjugate of that of $z$ in $(\gamma_b)$, and the matrix
trace is independent of the chosen basis. It follows that
$\widehat E^*=\widehat E$. If $T\in M_n(L)$ obeys
$T^*ET=wE$ for $w\in K$, and $\widehat T$ is its multiplication
matrix on the $K$-coordinate vectors, the same expansion proves
\[
 x^*\widehat T^*\widehat E\widehat T y
 =\Tr_{L/K}((Tu)^*E(Tv))
 =w\Tr_{L/K}(u^*Ev)=wx^*\widehat E y.
\]
This proves $\widehat T^*\widehat E\widehat T=w\widehat E$ by
taking coordinate basis vectors for $x,y$.
Restriction once more from $K$ to $\Q$ gives entries
\begin{align*}
 &\Tr_{K/\Q}\!\left(\bar\beta_a\beta_c
       \Tr_{L/K}(\bar\gamma_b E_{ij}\gamma_d)\right)\\
 &\hspace{2em}=\Tr_{L/\Q}\!\left(
       \overline{\beta_a\gamma_b}E_{ij}\beta_c\gamma_d\right),
\end{align*}
by the trace transitivity just proved. These are exactly the entries
of the form obtained by direct restriction in the product basis.
For products of number fields, perform these calculations in each
component and sum with the specified trace weights. The formulas
are linear in the trace, so the same argument carries the full form
through the Butson towers defined in the introduction. The Lean proof
checks the coordinate pairing, the identity
$\widehat T^*\widehat E\widehat T=w\widehat E$, and the equality of
the two forms in the product basis.

To obtain a sign matrix, we also need an entry condition at the last
step. The next lemma allows any rational representation, including a
direct sum of copies of the regular representation above.

\begin{lemma}[Obtaining a sign matrix]
\label{lem:sign-restriction}
Let $n,d$ be positive integers, let $K$ be as above, and let
$\rho:K\longrightarrow M_d(\Q)$ be a
unital $\Q$-algebra homomorphism such that
$\rho(\bar z)=\rho(z)^{\mathsf T}$. Suppose that $N\in K^{n\times n}$
satisfies $NN^*=wI_n$ for $w\in\Q$, and that $F\in\Q^{d\times d}$ satisfies
$FF^{\mathsf T}=cI_d$ for $c\in\Q$. Form the matrix $H$ of order $dn$ with blocks
\[
 H_{ij}=\rho(N_{ij})F.
\]
Then $HH^{\mathsf T}=cwI_{dn}$. If every entry of every block
$\rho(N_{ij})F$ is a sign and $cw=dn$, then $H$ is a real Hadamard
matrix of order $dn$.
\end{lemma}

\begin{proof}
For each $i,j$, the $(i,j)$ block of the row Gram matrix is
\begin{align*}
 \sum_k H_{ik}H_{jk}^{\mathsf T}
 &=\sum_k\rho(N_{ik})FF^{\mathsf T}\rho(N_{jk})^{\mathsf T}\\
 &=c\sum_k\rho(N_{ik})\rho(\overline{N_{jk}})\\
 &=c\rho\!\left(\sum_kN_{ik}\overline{N_{jk}}\right)
 =cw\delta_{ij}I_d.
\end{align*}
The assumed entry condition gives $H_{ab}\in\{-1,1\}$ for every
position $(a,b)$, and $cw=dn$ gives the required Gram scale.
\end{proof}

For each scalar $z$ occurring in $N$, the entry condition is the
finite system of polynomial equations
\[
 \bigl(\rho(z)F\bigr)_{ab}^{2}=1
       \qquad(0\leq a,b<d).
\]
Over $\Q$ each of these equations is equivalent to the corresponding
entry being $1$ or $-1$, since $t^2-1=(t-1)(t+1)$.

\subsection{The sixth-root action from the \texorpdfstring{length-$631$}{length-631} construction}
\label{sec:sixth-root-action}

Keep the sign matrices $P,Q$ of order $d=2524$ obtained above. They
satisfy \eqref{eq:frame}. Put
\[
 \xi=\sqrt{-3}=\mathrm i\sqrt3,\qquad
 \zeta=\zeta_6=\frac{1+\xi}{2},\qquad
 K=\Q(\zeta)=\Q(\xi).
\]
Thus $\bar\zeta=1-\zeta$, $\zeta^2-\zeta+1=0$ and $\zeta^3=-1$.
The polynomial $t^2-t+1$ is irreducible over $\Q$: a rational root
$r$ would satisfy $(2r-1)^2=-3$, which is impossible in the ordered
field $\Q$. Consequently every element of $K$ has a unique expression
$a+b\zeta$ with $a,b\in\Q$.

Define
\[
 R=\frac1d QP^{\mathsf T}.
\]
Its rational entries are given by
\[
 R_{ij}=\frac1d\sum_{k=0}^{d-1}Q_{ik}P_{jk}.
\]
This determines the scalar action from the two sign matrices.

\begin{lemma}\label{lem:sixth-root-action}
The formula $\rho(a+b\zeta)=aI_d+bR$ defines an injective unital
$\Q$-algebra homomorphism $\rho:K\longrightarrow M_d(\Q)$ satisfying
\[
 \rho(\bar z)=\rho(z)^{\mathsf T},\qquad \rho(\zeta)P=Q.
\]
\end{lemma}

\begin{proof}
The identity $PP^{\mathsf T}=dI_d$ implies
$P^{-1}=P^{\mathsf T}/d$, hence also $P^{\mathsf T}P=dI_d$.
Using all three identities in \eqref{eq:frame}, we obtain
\begin{align*}
 RR^{\mathsf T}
 &=d^{-2}QP^{\mathsf T}PQ^{\mathsf T}
   =d^{-1}QQ^{\mathsf T}=I_d,\\
 R+R^{\mathsf T}
 &=d^{-1}(QP^{\mathsf T}+PQ^{\mathsf T})=I_d,\\
 RP&=d^{-1}QP^{\mathsf T}P=Q.
\end{align*}
Substituting $R^{\mathsf T}=I_d-R$ into $RR^{\mathsf T}=I_d$ gives
$R^2-R+I_d=0$.

The relation $\zeta^2=\zeta-1$ gives
\[
 (a+b\zeta)(c+e\zeta)
       =(ac-be)+(ae+bc+be)\zeta.
\]
Expansion using $R^2=R-I_d$ gives exactly the same coefficients for
$(aI_d+bR)(cI_d+eR)$. Thus $\rho$ preserves multiplication; its
additivity, rational linearity and value $\rho(1)=I_d$ follow directly
from the definition. To check injectivity, suppose $aI_d+bR=0$.
If $b\ne0$, then $R=-(a/b)I_d$, so $-a/b$ would be a rational root
of $t^2-t+1$, which was excluded above. Hence $b=0$, and then $a=0$.
Finally,
\[
 \rho(\overline{a+b\zeta})
 =(a+b)I_d-bR=aI_d+bR^{\mathsf T}
 =\rho(a+b\zeta)^{\mathsf T}.
\]
\end{proof}

Although the field extension has degree $2$, the representation has
rational dimension $2524$. It makes $\Q^d$ into a
vector space over $K$ by $z\cdot v=\rho(z)v$. The dimension formula
$\dim_\Q\Q^d=[K:\Q]\dim_K\Q^d$ gives $\dim_K\Q^d=1262$.

We now compute the trace metric in the
$2524$ rational coordinates of this representation. Put $S=2R-I_d$. The identities above give
\[
 S^{\mathsf T}=-S,\qquad
 S^2=4R^2-4R+I_d=-3I_d,
\]
so multiplication by $\xi=2\zeta-1$ is represented by $S$.
For $u,v\in\Q^d$ define
\begin{equation}\label{eq:actual-hermitian-form}
 h(u,v)=\frac{u^{\mathsf T}v}{2}
                 -\frac{u^{\mathsf T}Sv}{6}\,\xi.
\end{equation}
This is a Hermitian form over $K$, conjugate linear in the first
argument and linear in the second. Indeed, skew symmetry of $S$ gives
$h(v,u)=\overline{h(u,v)}$. If $s=u^{\mathsf T}v$ and
$t=u^{\mathsf T}Sv$, then
\[
 h(u,Sv)=\frac t2+\frac s2\xi
       =\xi\left(\frac s2-\frac t6\xi\right)
       =\xi h(u,v).
\]
Together with rational bilinearity and $K=\Q+\Q\xi$, this proves
$K$-linearity in the second argument. Conjugate symmetry then proves
conjugate linearity in the first. Since
$\Tr_{K/\Q}(a+b\xi)=2a$ and $u^{\mathsf T}Su=0$, we obtain
\[
 \Tr_{K/\Q}h(u,v)=u^{\mathsf T}v,
 \qquad h(u,u)=\frac12u^{\mathsf T}u>0\quad(u\ne0).
\]
Thus this trace form is exactly the ordinary Euclidean form in the
coordinates used to construct $P,Q$. For comparison, on $K$ itself
the basis $(1,\zeta)$ gives
\[
 G=\begin{pmatrix}
 \Tr(1)&\Tr(\zeta)\\
 \Tr(\bar\zeta)&\Tr(\bar\zeta\zeta)
 \end{pmatrix}
 =\begin{pmatrix}2&1\\1&2\end{pmatrix},\qquad
 \rho_{\rm reg}(\zeta)=\begin{pmatrix}0&-1\\1&1\end{pmatrix}.
\]
Here $\rho_{\rm reg}$ is the multiplication matrix in the specified
two-element basis, rather than the representation $\rho$ of order
$2524$.

Now take
\[
 M=\begin{pmatrix}
 -1&\zeta&\zeta\\
 \zeta&-1&\zeta\\
 \zeta&\zeta&-1
 \end{pmatrix}.
\]
Each row has squared norm $3$. The Hermitian product of two different
rows is $1-\zeta-\bar\zeta=0$. Hence $MM^*=3I_3$.
The two scalars occurring in it give the sign matrices
\[
 \rho(-1)P=-P,\qquad \rho(\zeta)P=Q.
\]
Lemma~\ref{lem:sign-restriction}, with $F=P$ and $c=d$, therefore gives
\[
 H=\begin{pmatrix}-P&Q&Q\\Q&-P&Q\\Q&Q&-P\end{pmatrix},
 \qquad HH^{\mathsf T}=3dI_{3d}=7572I_{7572}.
\]
The Gram identity can also be checked directly: a diagonal block is
$PP^{\mathsf T}+2QQ^{\mathsf T}=3dI_d$, and an off-diagonal block is
$-PQ^{\mathsf T}-QP^{\mathsf T}+QQ^{\mathsf T}=0$.

More generally, each of the four scalars
\begin{equation}\label{eq:four-scalars}
 1,\quad\zeta,\quad-1,\quad-\zeta
\end{equation}
has a sign matrix image after multiplication by $P$, namely
$P,Q,-P,-Q$, respectively. Any matrix $N$ of order $n$ with entries
in \eqref{eq:four-scalars} and $NN^*=nI_n$ therefore gives a real
Hadamard matrix of order $2524n$ by the block formula
$H_{ij}=\rho(N_{ij})P$.
The entry condition fails for the sixth root $\zeta^2$, which gives
\[
 \rho(\zeta^2)P=(R-I_d)P=Q-P=2V,
\]
where $P=U-V$ and $Q=U+V$ as above. The entries of $V$ lie in
$\{0,1,-1\}$, and $VV^{\mathsf T}=pI_d$ gives exactly $p$ nonzero
entries in each row of length $4p$. Thus $2V$ has both zero entries and
entries of absolute value $2$.

\section{Finite commuting inputs and their scalar algebras}\label{app:commuting-details}

\subsection{Thirteen finite commuting quadruples}\label{sec:williamson}

We now take $p=631$. By a Williamson quadruple of order $w$ we mean four
symmetric, pairwise commuting sign matrices $A_0,A_1,A_2,A_3$ satisfying
$\sum_j A_j^2=4wI_w$. Symmetry and commutation imply
$A_iA_j^{\mathsf T}=A_iA_j=A_jA_i=A_jA_i^{\mathsf T}$, so
Proposition~\ref{prop:substitution} applies.
The thirteen quadruples below come from the small-order
Sage table~\cite{sage}. Combining these known sources with the
length-$631$ construction gives the new orders.

For each order $w$, the table gives the first rows of the four
circulants, in the order $A_0,A_1,A_2,A_3$.
Each word is read from left to right at indices $0,\ldots,w-1$;
$+$ means $1$ and $-$ means $-1$.
\begin{center}\scriptsize
\begin{tabular}{rl}
$w$&four first rows, in order\\\hline
$3$&\texttt{+++}\\
&\texttt{+--}\\
&\texttt{+--}\\
&\texttt{+--}\\
\hline
$7$&\texttt{+--++--}\\
&\texttt{+-+--+-}\\
&\texttt{++----+}\\
&\texttt{+------}\\
\hline
$9$&\texttt{+---++---}\\
&\texttt{+--+--+--}\\
&\texttt{+-+----+-}\\
&\texttt{++------+}\\
\hline
$13$&\texttt{++++-+--+-+++}\\
&\texttt{+---+-++-+---}\\
&\texttt{++---+--+---+}\\
&\texttt{++---+--+---+}\\
\hline
$17$&\texttt{+---+++----+++---}\\
&\texttt{++-+---+--+---+-+}\\
&\texttt{+--+-++++++++-+--}\\
&\texttt{+-++-+++--+++-++-}\\
\hline
$23$&\texttt{++---+---+-++-+---+---+}\\
&\texttt{+-++-++--++++++--++-++-}\\
&\texttt{+++---++-+-++-+-++---++}\\
&\texttt{+++-+++-+------+-+++-++}\\
\hline
$29$&\texttt{+++---++--+-+----+-+--++---++}\\
&\texttt{+-+---++--+-++++++-+--++---+-}\\
&\texttt{++++-++-+---++++++---+-++-+++}\\
&\texttt{++--+--+-+++-++++-+++-+--+--+}\\
\hline
$31$&\texttt{++++++-+--+---++++---+--+-+++++}\\
&\texttt{+--++---+-+-++----++-+-+---++--}\\
&\texttt{+--++---+-+-++----++-+-+---++--}\\
&\texttt{+-----+-++-+++----+++-++-+-----}\\
\hline
$37$&\texttt{+--+-+-+-++---+--++++--+---++-+-+-+--}\\
&\texttt{+---++-++--+-+-++----++-+-+--++-++---}\\
&\texttt{+++++-+-----++----++----++-----+-++++}\\
&\texttt{+--+++-+-----+----++----+-----+-+++--}\\
\hline
$39$&\texttt{+++--+-+-----+--++----++--+-----+-+--++}\\
&\texttt{+++--++-+---+-+--+----+--+-+---+-++--++}\\
&\texttt{++++---+--++----+-+--+-+----++--+---+++}\\
&\texttt{+---++-+-+-----+++-++-+++-----+-+-++---}\\
\hline
$43$&\texttt{++---++++-+--+--++--------++--+--+-++++---+}\\
&\texttt{+++-+-++--+-+-++++-+----+-++++-+-+--++-+-++}\\
&\texttt{++-++++++----+-+--++-++-++--+-+----++++++-+}\\
&\texttt{+---++--++++-+-+++-++--++-+++-+-++++--++---}\\
\hline
$51$&\texttt{+---+++-++-+-+++--+++++--++--+++++--+++-+-++-+++---}\\
&\texttt{----+++-++-+-+++--+++++--++--+++++--+++-+-++-+++---}\\
&\texttt{-+--+----+-+++-+-+++++--+--+--+++++-+-+++-+----+--+}\\
&\texttt{-+--+----+-+++-+-+++++--+--+--+++++-+-+++-+----+--+}\\
\hline
$61$&\texttt{++--+--++--+-+-++++--+-----+------+-----+--++++-+-+--++--+--+}\\
&\texttt{++--+--++--+-+-++++--+-----+------+-----+--++++-+-+--++--+--+}\\
&\texttt{+---+-+-++++---++--+-++-+---++++++---+-++-+--++---++++-+-+---}\\
&\texttt{++++-+-+----+++--++-+--+-+++------+++-+--+-++--+++----+-+-+++}\\
\hline
\end{tabular}\end{center}

For every word $h$ in the table, $h(-x)=h(x)$, with arguments reduced
modulo its order $w$. Hence its circulant is symmetric. Commutativity was
proved in Section~\ref{sec:design}. If $h_0,h_1,h_2,h_3$ are the four
integer rows, the remaining condition is precisely
\[
 \sum_{j=0}^3\sum_{x=0}^{w-1}h_j(x)h_j(x+s)
 =\begin{cases}4w&s=0,\\0&1\leq s<w.\end{cases}
\]
Indeed these are the entries of the sum of the four row Grams by
\eqref{eq:circulant-gram}. The zero-shift value follows by counting the
$4w$ squared signs. For each of the thirteen orders, all nonzero-shift sums are $0$.
The following loop checks these sums, with \texttt{W[w]} denoting the
four printed words of order \texttt{w}:
\begin{verbatim}
for w, words in W.items():
    assert len(words) == 4
    assert all(len(h) == w and set(h) <= {'+', '-'} for h in words)
    rows = [[1 if z == '+' else -1 for z in h] for h in words]
    assert all(h[x] == h[-x % w] for h in rows for x in range(w))
    for s in range(w):
        c = sum(h[x] * h[(x+s) % w] for h in rows for x in range(w))
        assert c == (4*w if s == 0 else 0)
\end{verbatim}
The standalone checker in the public repository includes all the table
entries. The thirteen quadruples therefore give the
following Hadamard orders:
\[
\begin{array}{r|r@{\qquad}r|r@{\qquad}r|r}
w&2524w&w&2524w&w&2524w\\\hline
3&7572&7&17668&9&22716\\
13&32812&17&42908&23&58052\\
29&73196&31&78244&37&93388\\
39&98436&43&108532&51&128724\\
61&153964&&&&
\end{array}
\]
The two constructions of order $7572$ prove the same existence
statement, although their matrices may be inequivalent.

\subsection{Twelve further compatible quadruples}\label{sec:additional-quadruples}

The preceding subsection uses symmetric circulants. The substitution theorem
also applies when the first matrix is a symmetric back-circulant. We use
published near-Williamson data~\cite{near-williamson} and a
Williamson quadruple of order $69$~\cite{williamson69} as twelve
further inputs. All twelve quadruples were previously known.

For each row $a$ below, put $C(a)_{i,j}=a(j-i)$, reducing arguments
modulo its displayed width $w$. Let $R_w$ be the reversal matrix, defined
by $(R_w)_{i,j}=1$ when $i+j=w-1$ and $0$ otherwise. Thus $R_w^2=I_w$.
For $w\ne69$, the four matrices used here are
\[
 A_0=C(a_0)R_w,\qquad A_j=C(a_j)\quad(1\le j\le3).
\]
For $w=69$ use $A_j=C(a_j)$ for all four indices. Each group of four
words in the table is $(a_0,a_1,a_2,a_3)$, in that order; the signs and
residue indexing have the same meaning as in the preceding subsection.

\begin{center}\fontsize{5}{6}\selectfont
\begin{tabular}{rl}
$w$&four rows, in order\\\hline
$47$&\texttt{++-+-+++---+-+--+++-+-+---+--++-++-+--+-++-----}\\
&\texttt{+-+---+++-++++--------------------++++-+++---+-}\\
&\texttt{--+++-+----+++-++-+-+--++--+-+-++-+++----+-+++-}\\
&\texttt{--+++--+--++-++---+--+-++-+--+---++-++--+--+++-}\\
\hline
$53$&\texttt{++---++-++----+-+-+-+--++++++++--+-+-+-+----++-++----}\\
&\texttt{+---++-+-+--++-+--++++++-++++-++++++--+-++--+-+-++---}\\
&\texttt{+-++++--+---+-----++++-++----++-++++-----+---+--++++-}\\
&\texttt{+---+-++---+-++---+----++-++-++----+---++-+---++-+---}\\
\hline
$59$&\texttt{++----++++---++--+---+-++-+++--+++-++-+---+--++---++++-----}\\
&\texttt{+----++-++++-+-+++-+-++-+++-+--+-+++-++-+-+++-+-++++-++----}\\
&\texttt{+--+----++++-+-+-+--+--+---++--++---+--+--+-+-+-++++----+--}\\
&\texttt{+-----+---+-+--++++++--+---++++++---+--++++++--+-+---+-----}\\
\hline
$67$&\texttt{+-++-+-++--+---+--+++----+-++--+-++-+--+----+-+-+--+++++--++-+-+---}\\
&\texttt{+--+--+++--++++++-++-----+---+--------+---+-----++-++++++--+++--+--}\\
&\texttt{++--++---+-+++----++-+-+-+--+----++----+--+-+-+-++----+++-+---++--+}\\
&\texttt{+-+-++------+++++---+----+-+--++-++-++--+-+----+---+++++------++-+-}\\
\hline
$69$&\texttt{+-----+-+--++-++-++++---+--++-+-+-++-+-+-++--+---++++-++-++--+-+-----}\\
&\texttt{++++++-+-++--+--+----+++-++--+-+-+--+-+-+--++-+++----+--+--++-+-+++++}\\
&\texttt{+++--++-----++++-+----++---+---+-+--+-+---+---++----+-++++-----++--++}\\
&\texttt{+++--++-----++++-+----++---+---+-+--+-+---+---++----+-++++-----++--++}\\
\hline
$73$&\texttt{+-+-+++----+---+++++-------++---++-+-+--+-++++-++++++--+-+--++-+--+-+-++-}\\
&\texttt{+-----++--+-+++--+-+++++-+---+++--++--++--+++---+-+++++-+--+++-+--++-----}\\
&\texttt{+-+--++-------+-+-+++++--+--+-+--++----++--+-+--+--+++++-+-+-------++--+-}\\
&\texttt{+---++-+--++-+++-+--+++---+-+++++++-++-+++++++-+---+++--+-+++-++--+-++---}\\
\hline
$79$&\texttt{+---+++---+--++-----+---+-----+--++-+++---------+----+--+-+++++--+----++++--+++}\\
&\texttt{+-++--+++--+--+-+-----++++++-+--+--+++-++-+++--+--+-++++++-----+-+--+--+++--++-}\\
&\texttt{++---+-++-+++-+++--++-++-+-+-+-++-+----------+-++-+-+-+-++-++--+++-+++-++-+---+}\\
&\texttt{++-+--+---++---++-+-+-+-+++++---++++--+--+--++++---+++++-+-+-+-++---++---+--+-+}\\
\hline
$93$&\texttt{++--++-+--+-++--++++-+-+++-++--++++-++----+-+-+-++---++-+---++++++-+----+----++--++-+--++-+--}\\
&\texttt{++-----++++-+-++++-+-++-+-+-------++-+-+-----+--+-----+-+-++-------+-+-++-+-++++-+-++++-----+}\\
&\texttt{+---+---++--+-+---+++-++-+++-+--++-----+----++++++----+-----++--+-+++-++-+++---+-+--++---+---}\\
&\texttt{++-+-+--++++-++------++--+--++---+----+++-+--+--+--+-+++----+---++--+--++------++-++++--+-+-+}\\
\hline
$97$&\texttt{+++-+-----+----+------++-++-++---++++++-++++-+-+-++---++-+-+-++---+--++--+--++-+-++----++--+-+--+}\\
&\texttt{+--++-+--++-+++--++-++++----------++-+-+-+---++----++---+-+-+-++----------++++-++--+++-++--+-++--}\\
&\texttt{++-----+---+----++-++++---+-++++-+---+---+--++++--++++--+---+---+-++++-+---++++-++----+---+-----+}\\
&\texttt{+----++++----+--+---++-++-+--++-+-+-+-++-+-+----++----+-+-++-+-+-+-++--+-++-++---+--+----++++----}\\
\hline
$103$&\texttt{--+--+-+-++-++++++-++-+-+++--++-+++--+---++--+-++-++-+++-++--+++-----+-++++++-+++--++++---+-++--++++--+}\\
&\texttt{+-+-++++++-+-+---++-+-++++-++++-++--+----++-+------++------+-++----+--++-++++-++++-+-++---+-+-++++++-+-}\\
&\texttt{+-++--++-+-+-++--+-++--+-++++-+-++++--+-+++-------++++-------+++-+--++++-+-++++-+--++-+--++-+-+-++--++-}\\
&\texttt{----+++++-+--++---+++-+++-++++---++-+---+---++--+-++++-+--++---+---+-++---++++-+++-+++---++--+-+++++---}\\
\hline
$109$&\texttt{-+-+-+-+--+-+++++-++++----++++------+---+--+++-+--+----++++-++-+--++--+-+++--+-++-+++++-+---+++--++---+++-++-}\\
&\texttt{+--+++-+-++-+-+-+-+-+-++++++++-++-++--+----++--+++----++----+++--++----+--++-++-++++++++-+-+-+-+-+-++-+-+++--}\\
&\texttt{--+-+-+--+++--++++-++++-++-++--+--+++-++---+----+++++----+++++----+---++-+++--+--++-++-++++-++++--+++--+-+-+-}\\
&\texttt{--+-+++++++++-+-++-+--+-+--+--++-++--+++-+++------+++----+++------+++-+++--++-++--+--+-+--+-++-+-+++++++++-+-}\\
\hline
$127$&\texttt{+-+-----+++++++-++--+---+++-+-+-+-+++-++-++-+++--+++--+----++++++----+++++++---++-+-+--+--+--++-+-+-++--+++-++--++-+++--+++++-+}\\
&\texttt{+-+-+------+---++++--+++-----+-+--+-++++++++-+++++++---++-++-+----+-++-++---+++++++-++++++++-+--+-+-----+++--++++---+------+-+-}\\
&\texttt{+-+++-++-+--++++--+--+--+-+-++++---+--+++--++-++---+++-+-+--+-+--+-+--+-+-+++---++-++--+++--+---++++-+-+--+--+--++++--+-++-+++-}\\
&\texttt{++-+++--+++----++-++++-+-+-+---+++-----+----+-+++-++-++-++--++-++-++--++-++-++-+++-+----+-----+++---+-+-+-++++-++----+++--+++-+}\\
\hline
\end{tabular}
\end{center}

To apply the substitution theorem, first observe that for $j=1,2,3$
each printed row satisfies $a_j(-x)=a_j(x)$, so $C(a_j)$ is symmetric. At
$w=69$ this holds for $a_0$ as well. In every other case,
\[
 (C(a_0)R_w)_{i,j}=a_0(w-1-i-j),
\]
which is symmetric in $i,j$ without any assumption on $a_0$. A direct
entry calculation gives $R_wC(a_j)=C(a_j)R_w$ for each symmetric
circulant $C(a_j)$: both entries at $(i,j)$ are
$a_j(w-1-i-j)$. All circulants commute, as already proved. Hence
$C(a_0)R_w$ commutes with the other three matrices. Finally
\[
 (C(a_0)R_w)(C(a_0)R_w)^{\mathsf T}=C(a_0)C(a_0)^{\mathsf T}.
\]
It remains to sum the four periodic autocorrelations. The following
loop checks every shift, with \texttt{NW[w]} denoting the four words
printed at width \texttt{w}:
\begin{verbatim}
for w, words in NW.items():
    assert len(words) == 4
    assert all(len(h) == w and set(h) <= {'+', '-'} for h in words)
    a = [[1 if c == '+' else -1 for c in h] for h in words]
    symmetric = range(4) if w == 69 else range(1, 4)
    assert all(a[j][x] == a[j][-x % w]
               for j in symmetric for x in range(w))
    for t in range(w):
        c = sum(h[x]*h[(x+t) % w] for h in a for x in range(w))
        assert c == (4*w if t == 0 else 0)
\end{verbatim}
The repository checker includes all four words at each width. These
sums prove $\sum_jA_jA_j^{\mathsf T}=4wI_w$. Symmetry and commutation
were proved above, so Proposition~\ref{prop:substitution} gives the
twelve additional Hadamard orders
\[
\begin{array}{r|r@{\qquad}r|r@{\qquad}r|r}
w&2524w&w&2524w&w&2524w\\\hline
47&118628&53&133772&59&148916\\
67&169108&69&174156&73&184252\\
79&199396&93&234732&97&244828\\
103&259972&109&275116&127&320548\\
\end{array}
\]

We can also describe these sources by restriction of scalars.
Let $\mathcal A=\Q[A_0,A_1,A_2,A_3]\subseteq M_w(\Q)$ and let
$V=\Q^w$ with its standard inner product. The scalar action is the given
inclusion on $V$. The algebra is commutative, and its involution is the
identity, because its generators commute and are symmetric. Commuting
real symmetric matrices are simultaneously diagonalizable, so
$\mathcal A$ has no nonzero nilpotent elements. The structure theorem
for finite-dimensional commutative reduced rational algebras gives
\[
 \mathcal A\cong\prod_\nu K_\nu,\qquad
 V\cong\bigoplus_\nu K_\nu^{m_\nu},\qquad
 \sum_\nu m_\nu[K_\nu:\Q]=w.
\]
Here $K_\nu$ are totally real number fields, and the positive integers
$m_\nu$ record their module multiplicities, which may exceed one.
The normalized trace of the actual representation is
\[
 \tau(a)=\frac1w\operatorname{tr}_V(a)
 =\frac1w\sum_\nu m_\nu\Tr_{K_\nu/\Q}(a_\nu).
\]
Put $T=A_0+3A_1+5A_2+7A_3$. Exact matrix calculations give
$A_j=p_j(T)$ for four rational polynomials. Since $T\in\mathcal A$, this proves
$\mathcal A=\Q[T]$. The fields $K_\nu$ are therefore
$\Q[t]/(f_\nu)$ for the distinct monic irreducible factors $f_\nu$ of
$\det(tI_w-T)$. The table gives their degrees and module multiplicities. Each pair
is $([K_\nu:\Q],m_\nu)$; a repeated pair denotes
a separate factor, not a further power of one factor.
\[
\begin{array}{r|r|l}
w&\dim_\Q\mathcal A&([K_\nu:\Q],m_\nu)\\\hline
47&47&(1,1),\,(46,1)\\
53&53&(1,1),\,(52,1)\\
59&59&(1,1),\,(58,1)\\
67&67&(1,1),\,(66,1)\\
69&35&(1,2),\,(1,1),\,(11,2),\,(22,2)\\
73&25&(1,1),\,(24,3)\\
79&79&(1,1),\,(78,1)\\
93&93&(1,1),\,(1,1),\,(1,1),\,(30,1),\,(60,1)\\
97&97&(1,1),\,(96,1)\\
103&35&(1,1),\,(34,3)\\
109&37&(1,1),\,(36,3)\\
127&43&(1,1),\,(42,3)\\
\end{array}
\]
The matrix $T$ is symmetric, hence diagonalizable over $\mathbb R$.
Its minimal polynomial is therefore $M=\prod_\nu f_\nu$, with each
factor occurring once, and $M(T)=0$. Put $g_\nu=M/f_\nu$. The projector onto the
$\nu$th field component is $e_\nu(T)$, where
\[
 e_\nu(t)=g_\nu(t)\bigl(g_\nu(t)^{-1}\bmod f_\nu(t)\bigr)\bmod M(t).
\]
The inverse exists because the factors are distinct. Modulo $f_\mu$,
$e_\nu$ is $1$ if $\mu=\nu$ and $0$ otherwise. Thus the sum minus $1$
and every product with distinct indices vanish modulo $M$; evaluating at
$T$ proves that the projectors sum to the identity and their pairwise
products vanish. Applying them to
standard basis columns of $V$, and retaining linearly independent strings
$v,Tv,\ldots,T^{\deg f_\nu-1}v$, supplies every copy of $K_\nu$.
The accompanying program carries out this rational reconstruction.
In the resulting basis $B$ of $V$, the transported metric is
$B^{\mathsf T}B$, and the scalar action is $B^{-1}A_jB$. The program checks
both the intertwining and metric identities over the rationals.
In the original standard basis the metric is $I_w$ and the scalar images
are the sign matrices specified above. Applying this action to the weighted
source $\sum_jX_jA_j$ gives $\sum_jX_j\otimes A_j$, of order and Gram
scale $2524w$. The individual field components may therefore be nonflat before
rational reconstruction. The construction does not require these
noncyclic inputs to belong to $\Q[C_w]$.

\section{Spence starters, character fields and finite checks}\label{app:spence-details}

This appendix gives the starter rows, their finite checks and the field
models for the explicit matrices. The
uniform proof in Section~\ref{sec:spence-main} may start from Turyn's
classical source; the rows below specify particular representatives.
For $q=p^e$ and $w_0=(q+1)/2$, the full scalar algebra at stage $r$ is
$\Q[C_{w_0}\times(C_p)^{er}]$. Since $p$ is coprime to $w_0$, it decomposes as
\[
 \prod_{d\mid w_0}\Q(\zeta_d)\;\times\;
 \prod_{d\mid w_0}\Q(\zeta_{dp})^{(q^r-1)/(p-1)}.
\]
Factors of multiplicity zero are omitted. All factors enter the
normalized trace, which is the identity coefficient and gives the
identity metric in the inverse-group basis of
Section~\ref{sec:group-algebra}.

\subsection{Sixteen infinite families from Spence's recurrence}\label{sec:spence-rigorous}

Spence's classical recurrence~\cite[Theorem~4]{spence}, applied to
the eight initial quadruples below and combined with the length-$631$
construction, gives eight of our families. We verify its hypotheses here.
Section~\ref{sec:uniform-spence} gives a uniform prime-power theorem
and eight further specializations.

A \emph{sign matrix} is a real matrix whose entries belong to $\{1,-1\}$.
A matrix $A$ is symmetric if $A^{\mathsf T}=A$, and two square matrices
commute if $AB=BA$. Fix
\[
 q\in\{5,13,17,61,101,109,121,137\},\qquad w_0=(q+1)/2.
\]
We need four symmetric, pairwise commuting sign matrices
$D_0,E_0,F_0,G_0$ of order $w_0$ satisfying
\begin{equation}\label{eq:spence-starter-strong}
 (D_0-E_0)^2+(F_0-G_0)^2=4I_{w_0},\qquad
 (D_0+E_0)^2+(F_0+G_0)^2=4qI_{w_0}.
\end{equation}
The induction uses both identities; the weaker condition that the
sum of the four squares is $4w_0I_{w_0}$ does not suffice.

\subsubsection{The initial matrices}

For a row $h\colon\mathbb Z/w\mathbb Z\to\mathbb Z$, define its circulant
matrix by
\[
 \operatorname{Circ}(h)_{i,j}=h(j-i)
 \qquad(i,j\in\mathbb Z/w\mathbb Z).
\]
In the table below, row arguments are reduced modulo $w$.
The table gives the first rows $d,e,f,g$ of
$D_0,E_0,F_0,G_0$. A $+$ means $1$, a $-$ means $-1$, and each word lists
the entries at $0,1,\ldots,w_0-1$, in that order.

\begin{center}\scriptsize
\begin{tabular}{rcl}
$q$&row&entries\\\hline
$5$&$d$&\texttt{+++}\\
$5$&$e$&\texttt{-++}\\
$5$&$f$&\texttt{+--}\\
$5$&$g$&\texttt{+--}\\
\hline
$13$&$d$&\texttt{+-++++-}\\
$13$&$e$&\texttt{+-++++-}\\
$13$&$f$&\texttt{+--++--}\\
$13$&$g$&\texttt{---++--}\\
\hline
$17$&$d$&\texttt{+--++++--}\\
$17$&$e$&\texttt{+--++++--}\\
$17$&$f$&\texttt{+-+----+-}\\
$17$&$g$&\texttt{--+----+-}\\
\hline
$61$&$d$&\texttt{++++++-+--+---++++---+--+-+++++}\\
$61$&$e$&\texttt{-+++++-+--+---++++---+--+-+++++}\\
$61$&$f$&\texttt{+--++---+-+-++----++-+-+---++--}\\
$61$&$g$&\texttt{+--++---+-+-++----++-+-+---++--}\\
\hline
$101$&$d$&\texttt{+---+++-++-+-+++--+++++--++--+++++--+++-+-++-+++---}\\
$101$&$e$&\texttt{----+++-++-+-+++--+++++--++--+++++--+++-+-++-+++---}\\
$101$&$f$&\texttt{-+--+----+-+++-+-+++++--+--+--+++++-+-+++-+----+--+}\\
$101$&$g$&\texttt{-+--+----+-+++-+-+++++--+--+--+++++-+-+++-+----+--+}\\
\hline
$109$&$d$&\texttt{+-+--+-+-++--+-+++++-+++--++++--+++-+++++-+--++-+-+--+-}\\
$109$&$e$&\texttt{--+--+-+-++--+-+++++-+++--++++--+++-+++++-+--++-+-+--+-}\\
$109$&$f$&\texttt{+++----++-++--++----+-+-++++++++-+-+----++--++-++----++}\\
$109$&$g$&\texttt{+++----++-++--++----+-+-++++++++-+-+----++--++-++----++}\\
\hline
$121$&$d$&\texttt{++--+--++--+-+-++++--+-----+------+-----+--++++-+-+--++--+--+}\\
$121$&$e$&\texttt{++--+--++--+-+-++++--+-----+------+-----+--++++-+-+--++--+--+}\\
$121$&$f$&\texttt{+---+-+-++++---++--+-++-+---++++++---+-++-+--++---++++-+-+---}\\
$121$&$g$&\texttt{----+-+-++++---++--+-++-+---++++++---+-++-+--++---++++-+-+---}\\
\hline
$137$&$d$&\texttt{+-----+-+--++-++-++++---+--++-+-+-++-+-+-++--+---++++-++-++--+-+-----}\\
$137$&$e$&\texttt{------+-+--++-++-++++---+--++-+-+-++-+-+-++--+---++++-++-++--+-+-----}\\
$137$&$f$&\texttt{+++--++-----++++-+----++---+---+-+--+-+---+---++----+-++++-----++--++}\\
$137$&$g$&\texttt{+++--++-----++++-+----++---+---+-+--+-+---+---++----+-++++-----++--++}\\
\hline
\end{tabular}
\end{center}

Each row consists of signs and satisfies $h(-x)=h(x)$, so every
initial matrix is symmetric. For arbitrary rows $h,k$, multiplication gives
\[
 \bigl(\operatorname{Circ}(h)\operatorname{Circ}(k)\bigr)_{i,j}
 =\sum_{t\in\mathbb Z/w\mathbb Z}h(t)k(j-i-t).
\]
Replacing $t$ by $j-i-t$ interchanges $h$ and $k$.
Thus any two circulants of the same order commute.

In each of the eight cases, one of $d-e,f-g$ is zero and the other is
$2\delta_0$, where $\delta_0(0)=1$ and $\delta_0(x)=0$ for $x\ne0$.
Since $\operatorname{Circ}(\delta_0)=I$, this proves the first identity in
\eqref{eq:spence-starter-strong}. For the second, put
\[
 u=(d+e)/2,\qquad v=(f+g)/2,\qquad
 c(s)=\sum_{x=0}^{w_0-1}\bigl(u(x)u(x+s)+v(x)v(x+s)\bigr).
\]
The displayed rows give the following sums:
\[
\begin{array}{c|r|r|c}
 q&w_0&c(0)&(c(1),\ldots,c(w_0-1))\\\hline
 5&3&5&(0,\ldots,0)\\
 13&7&13&(0,\ldots,0)\\
 17&9&17&(0,\ldots,0)\\
 61&31&61&(0,\ldots,0)\\
 101&51&101&(0,\ldots,0)\\
 109&55&109&(0,\ldots,0)\\
 121&61&121&(0,\ldots,0)\\
 137&69&137&(0,\ldots,0)
\end{array}
\]
The rightmost vector has $w_0-1$ entries. The following integer
calculation checks these equalities, together with the signs, symmetry
and difference rows. The eight quadruples are included in the code, so
the check requires no external data file.
\begin{verbatim}
starters = {
    13: (
        '+-++++-',
        '+-++++-',
        '+--++--',
        '---++--',
    ),
    17: (
        '+--++++--',
        '+--++++--',
        '+-+----+-',
        '--+----+-',
    ),
    61: (
        '++++++-+--+---++++---+--+-+++++',
        '-+++++-+--+---++++---+--+-+++++',
        '+--++---+-+-++----++-+-+---++--',
        '+--++---+-+-++----++-+-+---++--',
    ),
    101: (
        '+---+++-++-+-+++--+++++--++--+++++--+++-+-++-+++---',
        '----+++-++-+-+++--+++++--++--+++++--+++-+-++-+++---',
        '-+--+----+-+++-+-+++++--+--+--+++++-+-+++-+----+--+',
        '-+--+----+-+++-+-+++++--+--+--+++++-+-+++-+----+--+',
    ),
    121: (
        '++--+--++--+-+-++++--+-----+------+-----+--++++-+-+--++--+--+',
        '++--+--++--+-+-++++--+-----+------+-----+--++++-+-+--++--+--+',
        '+---+-+-++++---++--+-++-+---++++++---+-++-+--++---++++-+-+---',
        '----+-+-++++---++--+-++-+---++++++---+-++-+--++---++++-+-+---',
    ),
    5: (
        '+++',
        '-++',
        '+--',
        '+--',
    ),
    109: (
        '+-+--+-+-++--+-+++++-+++--++++--+++-+++++-+--++-+-+--+-',
        '--+--+-+-++--+-+++++-+++--++++--+++-+++++-+--++-+-+--+-',
        '+++----++-++--++----+-+-++++++++-+-+----++--++-++----++',
        '+++----++-++--++----+-+-++++++++-+-+----++--++-++----++',
    ),
    137: (
        '+-----+-+--++-++-++++---+--++-+-+-++-+-+-++--+---++++-++-++--+-+-----',
        '------+-+--++-++-++++---+--++-+-+-++-+-+-++--+---++++-++-++--+-+-----',
        '+++--++-----++++-+----++---+---+-+--+-+---+---++----+-++++-----++--++',
        '+++--++-----++++-+----++---+---+-+--+-+---+---++----+-++++-----++--++',
    ),

}
for q, words in starters.items():
    w = (q + 1) // 2
    assert len(words) == 4
    assert all(len(h) == w and set(h) <= {'+', '-'} for h in words)
    a = [[1 if z == '+' else -1 for z in h] for h in words]
    assert all(h[x] == h[-x % w] for h in a for x in range(w))
    minus = [[a[0][x] - a[1][x] for x in range(w)],
             [a[2][x] - a[3][x] for x in range(w)]]
    plus = [[a[0][x] + a[1][x] for x in range(w)],
            [a[2][x] + a[3][x] for x in range(w)]]
    for s in range(w):
        def corr(rows):
            return sum(h[x] * h[(x+s) % w]
                       for h in rows for x in range(w))
        assert corr(minus) == (4 if s == 0 else 0)
        assert corr(plus) == (4*q if s == 0 else 0)
\end{verbatim}
All sums are computed with integers. For any row $h$,
\[
 \bigl(\operatorname{Circ}(h)\operatorname{Circ}(h)^{\mathsf T}\bigr)_{i,j}
 =\sum_{x=0}^{w-1}h(x)h(x+j-i).
\]
The rows $d\pm e$ and $f\pm g$ are symmetric, so their circulants equal
their transposes. The two correlation vectors therefore prove
\eqref{eq:spence-starter-strong} entry by entry. The Lean kernel
independently checks the same rows and integer equalities
in \texttt{Data/StrongStarters.lean} and
\texttt{Data/AdditionalSpence/}.

\subsubsection{The character matrices used in the recurrence}

For each of the eight values of $q$, define the field
$\mathbb F_q$ and its character matrix $K_q$ as follows.

For $q=5,13,17,61,101,109,137$, take
$\mathbb F_q=\mathbb Z/q\mathbb Z$. For $q=121$, take
\[
 \mathbb F_{121}=\mathbb F_{11}[u]/(u^2-2).
\]
The nonzero squares modulo $11$ are $1,3,4,5,9$. Thus $2$ is not a
square modulo $11$, $u^2-2$ is irreducible, and this quotient is a field.
Its elements are uniquely $a+bu$ with $0\leq a,b<11$, and its arithmetic is
\[
 (a+bu)(c+du)=(ac+2bd)+(ad+bc)u,
\]
with coefficients reduced modulo $11$. For numerical indexing, label $a+bu$ by the integer $a+11b$.
Field subtraction acts componentwise modulo $11$; subtraction modulo
$121$ would give a different operation.

For any of these fields, define its quadratic character
$\chi_q\colon\mathbb F_q\to\{0,1,-1\}$ by $\chi_q(0)=0$, with
$\chi_q(z)=1$ if $z$ is a nonzero square, and $\chi_q(z)=-1$ otherwise.
Set
\[
 (K_q)_{x,y}=\chi_q(y-x)\qquad(x,y\in\mathbb F_q),
 \qquad (J_q)_{x,y}=1.
\]
The following are the first rows of $K_q$ in the residue order
$0,1,\ldots,q-1$ for the seven prime values. The meaning of the signs is
as above, and $0$ denotes the zero entry.
\begin{center}\fontsize{5}{6}\selectfont
\begin{tabular}{rl}
$q$&$\bigl(\chi_q(0),\ldots,\chi_q(q-1)\bigr)$\\\hline
$13$&\texttt{0+-++----++-+}\\
$17$&\texttt{0++-+---++---+-++}\\
$61$&\texttt{0+-+++---+--+++++--++-+--+-+------+-+--+-++--+++++--+---+++-+}\\
$101$&\texttt{0+--+++--+---++-++-+++++++----++-+--++-----+-+-+-+--+-+-+-+-----++--+-++----+++++++-++-++---+--+++--+}\\
$5$&\texttt{0+--+}\\
$109$&\texttt{0+-+++-+-+--+--++---+++--+++++-+--+++-+----+-++-++----------++-++-+----+-+++--+-+++++--+++---++--+--+-+-+++-+}\\
$137$&\texttt{0++-+--+++-+--++++++--+--+--+-+-+-+-++++----+----++-----+--+++-+++--++--+++-+++--+-----++----+----++++-+-+-+-+--+--+--++++++--+-+++--+-++}\\
\end{tabular}
\end{center}
For $q=121$, the next table gives the eleven consecutive blocks in the
first row; each block lists $\chi_{121}(a+bu)$ as $a$ runs from $0$ to $10$.
\begin{center}\small
\begin{tabular}{rc@{\qquad}rc}
$b$&values&$b$&values\\\hline
$0$&\texttt{0++++++++++}&$6$&\texttt{+-++----++-}\\
$1$&\texttt{+---++++---}&$7$&\texttt{+-+--++--+-}\\
$2$&\texttt{++-+----+-+}&$8$&\texttt{++--+--+--+}\\
$3$&\texttt{++--+--+--+}&$9$&\texttt{++-+----+-+}\\
$4$&\texttt{+-+--++--+-}&$10$&\texttt{+---++++---}\\
$5$&\texttt{+-++----++-}&&\\
\end{tabular}
\end{center}
These blocks can also be obtained directly from the formula
\begin{equation}\label{eq:spence-char121}
 \chi_{121}(a+bu)=\chi_{11}(a^2-2b^2),
\end{equation}
where $\chi_{11}$ is given by the square list $1,3,4,5,9$.
The binomial theorem in characteristic $11$ gives $(a+bu)^{11}=a-bu$, because
$u^{11}=2^5u=-u$. Hence
\[
 (a+bu)^{12}=a^2-2b^2.
\]
For a nonzero element $z$ of $\mathbb F_{121}$, the square subgroup has
$60$ elements: the map $t\mapsto t^2$ has precisely the two preimages
$t,-t$ at each nonzero square. All these squares satisfy $z^{60}=1$ by
Lagrange's theorem. Since a nonzero polynomial of degree $60$ over a field
has at most $60$ roots, these are exactly the roots of $z^{60}=1$.
Also $z^{120}=1$, so $z^{60}$ is $1$ or $-1$. It follows that
$\chi_{121}(z)=z^{60}$, interpreting these two field elements as the
integer signs. The identical argument in $\mathbb F_{11}$ gives
$\chi_{11}(t)=t^5$ for $t\ne0$. The displayed twelfth-power identity now
proves \eqref{eq:spence-char121}; both sides also vanish at zero.

The recurrence uses the identities
\begin{equation}\label{eq:spence-paley}
 K_q^{\mathsf T}=K_q,\qquad
 K_q^2=qI_q-J_q,\qquad
 K_qJ_q=J_qK_q=0,\qquad J_q^2=qJ_q.
\end{equation}
The diagonal entries of $K_q$ are zero, and all its off-diagonal entries
are signs by the definition of $\chi_q$.

First, the nonzero squares form a subgroup of index two in
$\mathbb F_q^\times$, because the squaring map has two preimages at each
nonzero square. Its two cosets show that $\chi_q(xy)=\chi_q(x)\chi_q(y)$,
including the case in which one factor is zero. There are equally many
nonzero squares and nonsquares, whence
\[
 \sum_{x\in\mathbb F_q}\chi_q(x)=0.
\]
Also $-1$ is a square in each field. Explicit square roots are
$2,5,4,11,10,33,37$ for $q=5,13,17,61,101,109,137$, respectively,
and $4u$ for $q=121$.
Thus $\chi_q(-x)=\chi_q(x)$, proving the symmetry of $K_q$. The character
sum proves that all row and column sums of $K_q$ vanish, which gives
$K_qJ_q=J_qK_q=0$. Multiplication of the all-one matrix gives
$J_q^2=qJ_q$.

For the remaining square identity, define
\[
 T(a)=\sum_{t\in\mathbb F_q}\chi_q(t)\chi_q(t+a).
\]
If $a=0$, all $q-1$ nonzero terms are $1$, so $T(0)=q-1$.
If $a\ne0$, substituting $t=av$ and using multiplicativity gives
\[
 T(a)=\sum_{v\in\mathbb F_q}\chi_q(v(v+1)).
\]
For a fixed $v$, the number of $z\in\mathbb F_q$ satisfying
$z^2=v(v+1)$ is $1+\chi_q(v(v+1))$. Therefore the total number of such
pairs $(v,z)$ is $q+T(a)$. The invertible change of variables
\[
 x=2v+1,\qquad y=2z
\]
changes the equation into $(x-y)(x+y)=1$. Choosing any
$c\in\mathbb F_q^\times$ gives exactly one solution by setting
$x-y=c$, $x+y=c^{-1}$; division by $2$ is possible because the field has
odd characteristic. There are $q-1$ choices, so $q+T(a)=q-1$ and
$T(a)=-1$. Finally,
\[
 (K_qK_q^{\mathsf T})_{x,y}=T(y-x)
 =\begin{cases}q-1&x=y,\\-1&x\ne y.\end{cases}
\]
This is $qI_q-J_q$. Symmetry of $K_q$ completes the proof of
\eqref{eq:spence-paley}.

\subsubsection{The recursion and its proof}

Keep $q$ fixed. Starting from the four initial matrices, construct
$D_r,E_r,F_r,G_r$ recursively. Given a pair $(U,V)$ of matrices
of order $w_r$, define two matrices of order $w_rq$ by
\begin{equation}\label{eq:spence-pair-step}
 \begin{split}
 U'&=\tfrac12(U-V)\otimes J_q+
       \tfrac12(U+V)\otimes(K_q+I_q),\\
 V'&=\tfrac12(U-V)\otimes J_q+
       \tfrac12(U+V)\otimes(K_q-I_q).
 \end{split}
\end{equation}
Here $\otimes$ denotes the Kronecker product: the entry of $A\otimes B$
at row $(i,x)$ and column $(j,y)$ is $A_{i,j}B_{x,y}$.
Apply \eqref{eq:spence-pair-step} to $(D_r,E_r)$ to obtain
$(D_{r+1},E_{r+1})$, and to $(F_r,G_r)$ to obtain
$(F_{r+1},G_{r+1})$. The index sets are
\[
 \Omega_0=\mathbb Z/w_0\mathbb Z,\qquad
 \Omega_{r+1}=\Omega_r\times\mathbb F_q,
 \qquad w_r=|\Omega_r|=w_0q^r.
\]
The cardinality formula follows by induction: $|\Omega_0|=w_0$, and each
step multiplies the cardinality by $q$.

We prove by induction that the four matrices remain symmetric,
pairwise commuting sign matrices and that
\begin{equation}\label{eq:spence-induction-norms}
 \begin{split}
 M_r&:=(D_r-E_r)^2+(F_r-G_r)^2=4q^rI_{w_r},\\
 N_r&:=(D_r+E_r)^2+(F_r+G_r)^2=4q^{r+1}I_{w_r}.
 \end{split}
\end{equation}
The initial case was proved above. For the induction step, consider
first the entries.

Let $u,v\in\{1,-1\}$ be corresponding entries of $U,V$.
If $u=-v$, then $(u+v)/2=0$ and $(u-v)/2=u$, so both new entries are $u$
because every entry of $J_q$ is $1$. If $u=v$, then $(u-v)/2=0$ and
$(u+v)/2=u$. Each entry of $K_q+I_q$ and of $K_q-I_q$ is a sign: off
the diagonal it is the corresponding nonzero entry of $K_q$, and on the
diagonal it is $1$ or $-1$, respectively. Thus both new entries are signs in either case, and all four new
matrices are sign matrices.

The transpose of a Kronecker product is the Kronecker product of the
transposes of its factors. All factors in \eqref{eq:spence-pair-step} are symmetric,
so the new matrices are symmetric. For commutativity, use
\[
 (A\otimes B)(C\otimes D)=AC\otimes BD.
\]
The first factors are linear combinations of the old four matrices
and commute by the induction hypothesis. The second factors are linear
combinations of $I_q,J_q,K_q$, which commute by
\eqref{eq:spence-paley}. Hence all Kronecker summands commute, and
so do the four new matrices.

For the norms, adding and subtracting the two equations in
\eqref{eq:spence-pair-step} gives
\[
 U'-V'=(U+V)\otimes I_q,\qquad
 U'+V'=(U-V)\otimes J_q+(U+V)\otimes K_q.
\]
In the square of the last expression, both mixed terms vanish because
$J_qK_q=K_qJ_q=0$. Thus, using \eqref{eq:spence-paley},
\[
 \begin{split}
 (U'+V')^2
 &=(U-V)^2\otimes qJ_q+(U+V)^2\otimes(qI_q-J_q)\\
 &=q(U+V)^2\otimes I_q+
       \bigl(q(U-V)^2-(U+V)^2\bigr)\otimes J_q.
 \end{split}
\]
Applying these formulas to both pairs gives
\[
 M_{r+1}=N_r\otimes I_q,\qquad
 N_{r+1}=qN_r\otimes I_q+(qM_r-N_r)\otimes J_q.
\]
By the induction hypothesis $qM_r-N_r=0$. Therefore
\[
 M_{r+1}=4q^{r+1}I_{w_{r+1}},\qquad
 N_{r+1}=4q^{r+2}I_{w_{r+1}},
\]
which proves \eqref{eq:spence-induction-norms} and completes the induction.

Expanding the two squares for each pair gives
$(U-V)^2+(U+V)^2=2U^2+2V^2$. Consequently
\begin{equation}\label{eq:spence-total-norm}
 \begin{split}
 D_rD_r^{\mathsf T}+E_rE_r^{\mathsf T}
   +F_rF_r^{\mathsf T}+G_rG_r^{\mathsf T}
 &=\tfrac12(M_r+N_r)\\
 &=2(q+1)q^rI_{w_r}=4w_rI_{w_r}.
 \end{split}
\end{equation}
Moreover, any two of these matrices, say $A,B$, satisfy
$AB^{\mathsf T}=AB=BA=BA^{\mathsf T}$, by symmetry and commutativity.
Thus the four matrices satisfy the norm and pairwise relations in
the substitution theorem.

The index set is the finite abelian group
\[
 \Omega_r=\mathbb Z/w_0\mathbb Z\times(\mathbb F_q,+)^r.
\]
All four matrices have the form $A_{x,y}=a(y-x)$ on this group.
Indeed this is true for the initial circulants, and $I_q,J_q,K_q$ also
have entries depending only on $y-x$; the Kronecker products and sums in
the recursion preserve this property. In the case $q=121$, the additive
factor is $(\mathbb Z/11\mathbb Z)^2$ at each step.

\subsubsection{The resulting real Hadamard orders}

Let $X_0,X_1,X_2,X_3$ be the four matrices of order $4p=2524$ from the
length-$p=631$ construction. They satisfy
\[
 X_iX_i^{\mathsf T}=pI_{4p},\qquad
 X_iX_j^{\mathsf T}+X_jX_i^{\mathsf T}=0\quad(i\ne j),
\]
and at each matrix position exactly one $X_i$ is nonzero, with value
$1$ or $-1$.

Put $(A_0,A_1,A_2,A_3)=(D_r,E_r,F_r,G_r)$ and define
\[
 H_{q,r}=\sum_{i=0}^3X_i\otimes A_i.
\]
At a given position there is precisely one nonzero summand, equal to a
product of two signs. Thus every entry of $H_{q,r}$ is a sign. For each
pair $i\ne j$, symmetry and commutativity give
$A_iA_j^{\mathsf T}=A_jA_i^{\mathsf T}$, so the two corresponding terms
in the Gram product cancel. The remaining terms, by
\eqref{eq:spence-total-norm}, are
\[
 \begin{split}
 H_{q,r}H_{q,r}^{\mathsf T}
 &=pI_{4p}\otimes\sum_{i=0}^3A_iA_i^{\mathsf T}\\
 &=4pw_rI_{4pw_r}.
 \end{split}
\]
This is the defining identity for a real Hadamard matrix of order
$4pw_r=1262(q+1)q^r$. In particular the eight formulas are
\[
\begin{array}{c|r|l}
 q&w_0&4pw_r\\\hline
 5&3&7572\cdot5^r\\
 13&7&17668\cdot13^r\\
 17&9&22716\cdot17^r\\
 61&31&78244\cdot61^r\\
 101&51&128724\cdot101^r\\
 109&55&138820\cdot109^r\\
 121&61&153964\cdot121^r\\
 137&69&174156\cdot137^r
\end{array}
\qquad(r\geq0).
\]
Each matrix is nonsingular because its Gram matrix is a positive
multiple of the identity, so its rank equals the displayed order. The
induction proves the result for every nonnegative integer $r$, without
constructing the full matrices.

For $q=109$ the order at $r=0$ is known. We start the family in
Theorem~\ref{thm:main} at $r=1$, replacing its parameter by $r+1$:
$138820\cdot109^{r+1}=15131380\cdot109^r$.

\subsubsection{A uniform prime-power source and eight further families}
\label{sec:uniform-spence}

Turyn's construction supplies a strong starter for every prime power
in the required congruence class. Combining it with Spence's recurrence
and the T-matrices of order $631$ gives the following theorem.

\begin{theorem}\label{thm:uniform-spence}
For every prime power $q\equiv1\pmod4$ and every integer $r\geq0$,
there is a real Hadamard matrix of order
\[
 1262(q+1)q^r.
\]
\end{theorem}
\begin{proof}
Turyn's construction~\cite{turyn1972} supplies symmetric commuting
circulants $R+I,R-I,S,S$ of order $w_0=(q+1)/2$, with sign entries
and $R^2+S^2=qI$; see
\cite[Theorem~2 and Lemma~1, p.~352]{seberry-balonin}.
Order the four initial matrices as
\[
 D_0=E_0=S,\qquad F_0=R+I,\qquad G_0=R-I.
\]
Their difference norm is $4I$ and their sum norm is
$4(S^2+R^2)=4qI$, proving \eqref{eq:spence-starter-strong}.
For any such prime power the finite field $\F_q$ exists, and $-1$ is
a square because its multiplicative group is cyclic and $4\mid q-1$.
The quadratic-character proof above therefore gives
\eqref{eq:spence-paley} on $\F_q$ without change.
Apply Spence's recurrence~\cite[Theorem~4, p.~254]{spence} in
\eqref{eq:spence-pair-step}. The induction above gives symmetric,
commuting sign matrices with \eqref{eq:spence-induction-norms} for
every $r\geq0$. Proposition~\ref{prop:substitution}, equivalently
the Cooper--Wallis substitution~\cite[Theorem~3, p.~274]{cooperwallis},
then gives order $2524w_0q^r=1262(q+1)q^r$.
\end{proof}

The following eight choices give the remaining Spence families in
Theorem~\ref{thm:main}. Its seventeen families comprise sixteen
specializations of the uniform construction and the cubic family.
The uniform statement is not counted separately.
\[
\begin{array}{r|r|l}
q&w_0&1262(q+1)q^r\\\hline
25&13&32812\cdot25^r\\
73&37&93388\cdot73^r\\
157&79&199396\cdot157^r\\
181&91&229684\cdot181^r\\
193&97&244828\cdot193^r\\
233&117&295308\cdot233^r\\
10301&5151&13001124\cdot10301^r\\
30757&15379&38816596\cdot30757^r
\end{array}
\qquad(r\geq0).
\]

Each of these sequences contains infinitely many orders outside the
preceding nine families. Indeed, for sequences $a p^{er}$ and $b\ell^{fs}$
with distinct primes $p,\ell$, their $p$- and $\ell$-valuations determine
$r,s$, so the sequences have at most one common term. The eight added
multipliers are powers of distinct primes. The only prime shared with
a preceding multiplier is $5$, in the multipliers $25$ and $5$;
the quotient of the two initial terms is $32812/7572=13/3$, so those
sequences are disjoint. Thus each added family contains infinitely many
orders outside the other sixteen. Some initial orders coincide:
for example, $295308=32812\cdot3^2$. Equality of orders alone gives no
conclusion about equivalence of the corresponding matrices.

\paragraph{Finite recipes and the field of order $25$.}
For $q=25$, use the following four first rows of length $13$:
\[
\begin{array}{c|l}
d&\texttt{----+-++-+---}\\
e&\texttt{+---+-++-+---}\\
f&\texttt{--+++-++-+++-}\\
g&\texttt{--+++-++-+++-}
\end{array}
\]
These rows are obtained by changing signs in the width-$13$ input above.
Their cyclic correlations satisfy both strong identities at $q=25$.
For its character core use
\[
 \F_{25}=\F_5[u]/(u^2-2),\qquad
 (a+bu)(c+du)=(ac+2bd)+(ad+bc)u.
\]
The nonzero squares modulo $5$ are $1,4$, so $2$ is a nonsquare and this
is a field. Index $a+bu$ by $a+5b$, with $0\leq a,b<5$.
Field subtraction is componentwise modulo $5$. Its quadratic character
is $\chi_{25}(0)=0$ and $\chi_{25}(z)=z^{12}$ at nonzero $z$, with
the values $1,4$ interpreted as integer signs $1,-1$.
The same square-subgroup and polynomial-root argument used for
\eqref{eq:spence-char121} proves this exponent formula.
The recurrence group is
$\mathbb Z/13\mathbb Z\times(\F_{25},+)^r$, with each additive field
factor represented by two coordinates modulo $5$.

For each prime $q$ in the next table, take
$\F_q[\alpha]/(\alpha^2-d)$, $g=c+\alpha$ and
$g^{(q+1)/2}=\delta\alpha$. The Turyn formulas
\eqref{eq:paired-WT-rows}, with the field parameter renamed from $r$
to $q$, specify the starter $(s,s,h+e,h-e)$.
\[
\begin{array}{r|r|r|r|r}
q&d&c&\delta&w_0\\\hline
73&5&4&22&37\\
157&2&6&86&79\\
181&2&2&180&91\\
193&5&7&146&97\\
233&3&3&85&117\\
10301&2&6&2885&5151\\
30757&2&6&27180&15379
\end{array}
\]
The program in Appendix~\ref{app:extended-spence-integer} checks the
nonsquares, generator orders and denominators in this table. It
reconstructs the eight starters and verifies both strong norm identities
at every group coefficient. It also checks every cyclic Gram coefficient
of the prime-field character cores, and the full order-$25$ core using
the field arithmetic above.

For the first six parameters, the same program constructs the first
recurrence step and checks every group correlation. The resulting
Hadamard orders are
\[
\begin{array}{r|r|r|l}
q&w_1&2524w_1&\text{order status}\\\hline
25&325&820300&\text{Known}\\
73&2701&6817324&\text{Known}\\
157&12403&31305172&\text{New}\\
181&16471&41572804&\text{Known}\\
193&18721&47251804&\text{New}\\
233&27261&68806764&\text{New}
\end{array}
\]
Here ``New'' follows the convention in Section~1. On 28 November 2026
we checked classical construction criteria, thirteen Hexagon source
archives, the announcement concerning Alp\"oge's constructions and the
survey~\cite{alpoge-primary,survey}, and searched for the
individual orders. We found no earlier construction for the three orders
marked New. The known orders follow from the constructions in
Table~\ref{tab:known-orders}.
The source norms and T631 substitution prove the Gram and sign
conditions without forming the final matrices. For $q=10301,30757$,
we checked the finite starters independently but did not compute their
first-step coefficient rows. Those first steps are therefore omitted from
the finite list above, although Theorem~\ref{thm:uniform-spence} proves
existence at every step. The uniform Lean theorem specializes to all
eight families and the six listed examples.

\subsection{Integer check for the additional Spence sources}
\label{app:extended-spence-integer}

The following standard-library program uses the function \texttt{prime}
from Appendix~\ref{app:integer} and the parameter table and four order-$13$
words printed in Section~\ref{sec:uniform-spence}. It checks every cyclic
shift of each prime core and starter and constructs the six smaller
first recurrence sources in full.

The bitset calculation recovers every Gram entry from the following
autocorrelations.
For a ternary row, let $P,N$ be the bitsets of its positive and negative
supports. For a group shift, let $P_s,N_s$ be the corresponding shifted
bitsets. Its autocorrelation is
\[
 |P\cap P_s|+|N\cap N_s|-|P\cap N_s|-|N\cap P_s|.
\]
Python's \texttt{bit\_count} computes each cardinality exactly.
For a coordinate of size $d$ and stride $t$, each block has $dt$ bits;
a shift of $b$ positions moves the first $bt$ bits to the end of its own
block. The masks in \texttt{group\_operations} repeat these block
boundaries, so no bits cross into another coordinate block. Recursing
through the coordinate sizes enumerates each group shift once. The
half-difference norms must equal $q^r\delta_{s,0}$ and the half-sum norms
$q^{r+1}\delta_{s,0}$, which are precisely the two strong matrix norms
after multiplication by $4$. Group development and the separately
checked symmetry identify these autocorrelations with all Gram entries.
These integer support operations avoid quadratic Python loops for the
large cyclic fields. The calculation uses neither floating-point
arithmetic nor an external matrix package.

{\footnotesize
\begin{verbatim}
# BEGIN_EXTENDED_SPENCE
# Independent finite recipes for the eight additional all-parameter families.
EXTENDED_TURYN_PARAMETERS = [
    (73, 5, 4, 22), (157, 2, 6, 86), (181, 2, 2, 180),
    (193, 5, 7, 146), (233, 3, 3, 85),
    (10301, 2, 6, 2885), (30757, 2, 6, 27180),
]
EXTENDED_25_WORDS = ('----+-++-+---', '+---+-++-+---',
                     '--+++-++-+++-', '--+++-++-+++-')
EXTENDED_SMALL = (25, 73, 157, 181, 193, 233)

def prime_divisors(n):
    result = []
    d = 2
    while d*d <= n:
        if n % d == 0:
            result.append(d)
            while n % d == 0:
                n //= d
        d += 1
    if n > 1:
        result.append(n)
    return result

def extended_turyn(q, d, c, delta):
    assert prime(q) and q % 4 == 1
    assert pow(d, (q-1)//2, q) == q-1
    def mul(x, y):
        return ((x[0]*y[0]+d*x[1]*y[1]) % q,
                (x[0]*y[1]+x[1]*y[0]) % q)
    def power(x, n):
        z = (1, 0)
        while n:
            if n & 1:
                z = mul(z, x)
            x = mul(x, x)
            n //= 2
        return z
    g, order, w = (c, 1), q*q-1, (q+1)//2
    assert power(g, order) == (1, 0)
    assert all(power(g, order//p) != (1, 0)
               for p in prime_divisors(order))
    assert power(g, w) == (0, delta) and delta
    inverse, z, b = pow(delta, -1, q), (1, 0), []
    for j in range(q+1):
        x = -2*z[1]*inverse % q
        value = pow(x, (q-1)//2, q) if x else 0
        b.append(-1 if value == q-1 else value)
        z = mul(z, g)
    h = [(-1)**k*b[2*k] for k in range(w)]
    o = [(-1)**k*b[2*k+1] for k in range(w)]
    s = [o[(k+(w-1)//2) % w] for k in range(w)]
    return [s, s, [h[k]+(k == 0) for k in range(w)],
                  [h[k]-(k == 0) for k in range(w)]]

def support_mask(row, value):
    data = bytearray((len(row)+7)//8)
    for i, x in enumerate(row):
        if x == value:
            data[i >> 3] |= 1 << (i & 7)
    return int.from_bytes(data, 'little')

def group_operations(dims):
    n = 1
    for d in dims:
        n *= d
    mask, stride, operations = (1 << n)-1, n, []
    for d in dims:
        stride //= d
        block = d*stride
        repeat = mask//((1 << block)-1)
        operations.append([(b*stride, block-b*stride,
            ((1 << (block-b*stride))-1)*repeat,
            ((1 << (b*stride))-1)*repeat) for b in range(d)])
    return n, operations

def all_group_correlations(rows, dims, expected):
    """Exact ternary dot products for every direct-product group shift."""
    n, operations = group_operations(dims)
    assert all(len(row) == n and set(row) <= {-1, 0, 1} for row in rows)
    planes = tuple(support_mask(row, value)
                   for value in (1, -1) for row in rows)
    count, channels = 0, len(rows)
    def visit(axis, shifted, origin):
        nonlocal count
        if axis == len(dims):
            correlations = []
            for j in range(channels):
                p, m = planes[j], planes[j+channels]
                sp, sm = shifted[j], shifted[j+channels]
                correlations.append((p & sp).bit_count()+(m & sm).bit_count()
                    -(p & sm).bit_count()-(m & sp).bit_count())
            assert correlations == expected(origin, correlations)
            count += 1
            return
        for shift, left, low, wrap in operations[axis]:
            moved = shifted if shift == 0 else tuple(
                ((x >> shift) & low) | ((x & wrap) << left) for x in shifted)
            visit(axis+1, moved, origin and shift == 0)
    visit(0, planes, True)
    assert count == n
    return count

def extended_strong_check(rows, dims, q, r):
    n = len(rows[0])
    assert len(rows) == 4 and all(len(row) == n and set(row) <= {-1, 1}
                                for row in rows)
    # Group inversion is performed digit by digit in the declared dimensions.
    for i in range(n):
        remaining, inverse, stride = i, 0, n
        for d in dims:
            stride //= d
            digit, remaining = divmod(remaining, stride)
            inverse += (-digit % d)*stride
        assert all(row[i] == row[inverse] for row in rows)
    parts = [[(rows[0][i]-rows[1][i])//2 for i in range(n)],
             [(rows[2][i]-rows[3][i])//2 for i in range(n)],
             [(rows[0][i]+rows[1][i])//2 for i in range(n)],
             [(rows[2][i]+rows[3][i])//2 for i in range(n)]]
    def expected(origin, values):
        assert values[0]+values[1] == (q**r if origin else 0)
        assert values[2]+values[3] == (q**(r+1) if origin else 0)
        return values
    return all_group_correlations(parts, dims, expected)

def extended_character(q):
    if q != 25:
        assert prime(q) and q % 4 == 1
        squares = {a*a % q for a in range(1, q)}
        row = [0]+[1 if a in squares else -1 for a in range(1, q)]
        assert all(row[i] == row[-i % q] for i in range(q))
        all_group_correlations([row], (q,),
            lambda origin, values: [q-1 if origin else -1])
    else:
        # GF25=GF5[u]/(u^2-2), indexed by a+5b. Exponent12 is independent
        # of the norm shortcut used by the construction repository.
        assert pow(2, 2, 5) == 4
        def mul(x, y):
            return ((x[0]*y[0]+2*x[1]*y[1]) % 5,
                    (x[0]*y[1]+x[1]*y[0]) % 5)
        row = []
        for i in range(25):
            z, x, exponent = (1, 0), (i % 5, i//5), 12
            while exponent:
                if exponent & 1:
                    z = mul(z, x)
                x = mul(x, x)
                exponent //= 2
            assert z in ((0, 0), (1, 0), (4, 0))
            row.append(0 if z == (0, 0) else 1 if z == (1, 0) else -1)
        sub = lambda a, b: (a % 5-b % 5) % 5+5*((a//5-b//5) % 5)
        core = [[row[sub(j, i)] for j in range(25)] for i in range(25)]
        assert all(core[i][j] == core[j][i]
                   for i in range(25) for j in range(25))
        assert all(sum(a) == 0 for a in core)
        assert all(sum(core[i][k]*core[j][k] for k in range(25))
                   == 25*(i == j)-1 for i in range(25) for j in range(25))
    assert row[0] == 0 and sum(row) == 0 and set(row[1:]) == {-1, 1}
    return row

extended_starters = {25: [[1 if c == '+' else -1 for c in word]
                          for word in EXTENDED_25_WORDS]}
extended_starters.update({q: extended_turyn(q, d, c, delta)
                         for q, d, c, delta in EXTENDED_TURYN_PARAMETERS})
extended_finite_checks = []
for q, rows in extended_starters.items():
    w = (q+1)//2
    assert all(len(row) == w for row in rows)
    extended_strong_check(rows, (w,), q, 0)
    chi = extended_character(q)
    if q in EXTENDED_SMALL:
        expanded = []
        for a, b in ((rows[0], rows[1]), (rows[2], rows[3])):
            for sign in (1, -1):
                expanded.append([(a[k]-b[k])//2
                    +(a[k]+b[k])//2*(chi[x]+sign*(x == 0))
                    for k in range(w) for x in range(q)])
        dims = (w, 5, 5) if q == 25 else (w, q)
        extended_strong_check(expanded, dims, q, 1)
        extended_finite_checks.append((q, w*q, 2524*w*q))
assert extended_finite_checks == [(25, 325, 820300), (73, 2701, 6817324),
    (157, 12403, 31305172), (181, 16471, 41572804),
    (193, 18721, 47251804), (233, 27261, 68806764)]

# Positive prior recipes for the three recovered known first members.
assert prime(410149) and 410149 % 4 == 1 and 2*(410149+1) == 820300
assert prime(3408661) and 3408661 % 4 == 1 and 2*(3408661+1) == 6817324
assert prime(1598953) and 1598953 % 4 == 1
assert (1598953+1)//2 == 799477 and 4*13*799477 == 41572804

# Different growth primes give at most one intersection, by prime valuations.
# The sole common growth prime is new25 versus old5; their bases have
# different 13-valuations, so those two families have no intersection.
OLD_FAMILIES = [(7572,5), (17668,13), (22716,17), (32812,3), (78244,61),
    (128724,101), (153964,121), (174156,137), (15131380,109)]
EXTENDED_FAMILIES = [(1262*(q+1), q) for q in extended_starters]
assert len(OLD_FAMILIES+EXTENDED_FAMILIES) == 17
for i, (base, ratio) in enumerate(EXTENDED_FAMILIES):
    assert ratio % 4 == 1 and len(prime_divisors(ratio)) == 1
    for other_base, other_ratio in OLD_FAMILIES+EXTENDED_FAMILIES[:i]:
        if prime_divisors(ratio) == prime_divisors(other_ratio):
            assert (base, ratio, other_base, other_ratio) == (32812,25,7572,5)
            assert base % 13 == 0 and other_base % 13 != 0
# END_EXTENDED_SPENCE
\end{verbatim}
}

\section{The cubic seed and tripling identities}\label{app:cubic-details}

\subsection{An explicit cubic family}
\label{sec:cubic-family}

We obtain matrices of every order
$32812\cdot3^r$, for all integers $r\geq0$, by iterating the classical
sixth-root tripling construction~\cite{unreal}. We first specify the
starting pair and then prove the tripling step.

\begin{lemma}[The starting pair of order $13$]\label{lem:seed13}
There are sign matrices $A_0,B_0$ of order $13$ satisfying
\begin{equation}\label{eq:cubic-pair}
 A_0B_0^{\mathsf T}=B_0A_0^{\mathsf T},\qquad
 A_0A_0^{\mathsf T}+3B_0B_0^{\mathsf T}=52I_{13}.
\end{equation}
\end{lemma}

\begin{proof}
Table~\ref{tab:seed13} specifies their rows in order $0,\ldots,12$:
each $+$ means the integer $1$ and each $-$ means the integer $-1$.
The corresponding sixth-root source is the known order-$13$ example
$M_{13A}^{(0)}$ up to multiplication of rows and columns by sixth roots of
unity~\cite{catalogue}. We check the two identities directly from these integer entries.
In the last column, $L$ denotes the symmetric matrix
with zero diagonal whose entries above the diagonal are $1$ at the
listed indices and $0$ at the unlisted indices.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{rlll}
$i$&row $i$ of $A_0$&row $i$ of $B_0$&$\{j>i:L_{ij}=1\}$\\\hline
$0$ &\texttt{+------------}&\texttt{+++++++++++++}&$\varnothing$\\
$1$ &\texttt{---+++++++---}&\texttt{+++++++------}&$2,3,5,6,9,10$\\
$2$ &\texttt{----++++++--+}&\texttt{+++----+++--+}&$4,5,8,9,12$\\
$3$ &\texttt{---+++-+++--+}&\texttt{+---++-+--+++}&$4,6,7,10,11$\\
$4$ &\texttt{---++++-++--+}&\texttt{+--+--+-++++-}&$7,8,11,12$\\
$5$ &\texttt{--++--++--+++}&\texttt{+-+++---+-+-+}&$9,10,11,12$\\
$6$ &\texttt{-++-+---++++-}&\texttt{+-+-+-+--+-++}&$7,8,9,10$\\
$7$ &\texttt{-+++--++--+-+}&\texttt{+-+--+++-++--}&$8,9,11$\\
$8$ &\texttt{-++-++--+-++-}&\texttt{+-++-+-++--+-}&$9,12$\\
$9$ &\texttt{-+-+--++--+++}&\texttt{++-+-+---+-++}&$\varnothing$\\
$10$&\texttt{-++--+--++++-}&\texttt{++---++-+-+-+}&$11,12$\\
$11$&\texttt{-+++--++---++}&\texttt{++--+-+++--+-}&$12$\\
$12$&\texttt{-++-++---+++-}&\texttt{++-++--+-++--}&$\varnothing$\\\hline
\end{tabular}
\caption{The order-$13$ sign pair and the upper triangular entries of
the auxiliary symmetric matrix $L$.}
\label{tab:seed13}
\end{table}

To write the products compactly, let $E$ be the symmetric
$13\times13$ matrix whose entry $E_{ij}$ is $1$ precisely when $i\ne j$
and $i,j$ belong to the same one of the three sets
\[
 \{1,2,3,4\},\qquad\{5,7,9,11\},\qquad\{6,8,10,12\},
\]
and is $0$ otherwise. Finally, let $e_0=(1,0,\ldots,0)^{\mathsf T}
\in\Q^{13}$. Taking the dot products of the displayed rows gives
\begin{align}
 A_0A_0^{\mathsf T}&=16I_{13}-3J_{13}+12E,\label{eq:seed-a-gram}\\
 B_0B_0^{\mathsf T}&=12I_{13}+J_{13}-4E,\label{eq:seed-b-gram}\\
 A_0B_0^{\mathsf T}&=J_{13}-12e_0e_0^{\mathsf T}-4L.
 \label{eq:seed-ab-gram}
\end{align}
Each identity is a finite calculation from the table, using
\[
 (XY^{\mathsf T})_{ij}=\sum_{k=0}^{12}X_{ik}Y_{jk},
       \qquad X,Y\in\{A_0,B_0\}.
\]
For example, the $(0,0)$ entries in the three products are
$13,13,-11$, since row $0$ of $A_0$ has one plus sign and twelve
minus signs, whereas row $0$ of $B_0$ consists entirely of plus signs.
For distinct indices, the first two right sides give respectively
$(9,-3)$ when $E_{ij}=1$ and $(-3,1)$ when $E_{ij}=0$.
The last matrix has off-diagonal entry $-3$ at the pairs listed in
the table's last column, and $1$ at the other pairs. These cases cover
all row products.
In particular \eqref{eq:seed-ab-gram} is symmetric. Adding
\eqref{eq:seed-a-gram} and three times \eqref{eq:seed-b-gram} cancels
both $E$ and $J_{13}$ and leaves $(16+36)I_{13}=52I_{13}$.
This proves \eqref{eq:cubic-pair}.

The following integer loop checks the same calculation.
Let \texttt{A} and \texttt{B} be the arrays of rows in the table;
the loop checks all $169$ entries of both identities:
\begin{verbatim}
def dot(x, y):
    return sum(a*b for a, b in zip(x, y))
for i in range(13):
    for j in range(13):
        assert dot(A[i], B[j]) == dot(B[i], A[j])
        assert dot(A[i], A[j]) + 3*dot(B[i], B[j]) == 52*(i == j)
\end{verbatim}
\end{proof}

\begin{lemma}[The tripling step]\label{lem:tripling-step}
Suppose that $A,B$ are sign matrices of order $n$ satisfying
\begin{equation}\label{eq:general-cubic-pair}
 AB^{\mathsf T}=BA^{\mathsf T},\qquad
 AA^{\mathsf T}+3BB^{\mathsf T}=4nI_n.
\end{equation}
Define
\[
 C=\begin{pmatrix}0&1&-1\\-1&0&1\\1&-1&0\end{pmatrix},
 \qquad A'=B\otimes J_3,
 \qquad B'=A\otimes I_3+B\otimes C.
\]
Then $A',B'$ are sign matrices of order $3n$ and satisfy
\[
 A'B'^{\mathsf T}=B'A'^{\mathsf T},\qquad
 A'A'^{\mathsf T}+3B'B'^{\mathsf T}=4(3n)I_{3n}.
\]
\end{lemma}

\begin{proof}
Both matrices are indexed by
$\{0,\ldots,n-1\}\times\{0,1,2\}$. Their entries are
\[
 A'_{(i,a),(j,b)}=B_{ij},\qquad
 B'_{(i,a),(j,b)}=A_{ij}\delta_{ab}+B_{ij}C_{ab}.
\]
The first entry is a sign. In the second formula, if $a=b$ the entry
is $A_{ij}$, and if $a\ne b$ it is $C_{ab}B_{ij}$ with
$C_{ab}\in\{-1,1\}$. Thus every entry of $B'$ is also a sign.

Direct multiplication of the displayed $3\times3$ matrices gives
\[
 C^{\mathsf T}=-C,\quad
 CC^{\mathsf T}=
 \begin{pmatrix}2&-1&-1\\-1&2&-1\\-1&-1&2\end{pmatrix}
 =3I_3-J_3,\quad
 CJ_3=J_3C=0,\quad J_3^2=3J_3.
\]
The vanishing products with $J_3$ also follow from the zero row sums
and zero column sums of $C$. We use the identities
$(X\otimes Y)^{\mathsf T}=X^{\mathsf T}\otimes Y^{\mathsf T}$ and
$(X\otimes Y)(Z\otimes W)=XZ\otimes YW$; both follow by expanding a
matrix entry and separating the two finite summation indices.
Consequently
\begin{align*}
 A'B'^{\mathsf T}
 &=BA^{\mathsf T}\otimes J_3
    +BB^{\mathsf T}\otimes J_3C^{\mathsf T}
  =BA^{\mathsf T}\otimes J_3,\\
 B'A'^{\mathsf T}
 &=AB^{\mathsf T}\otimes J_3
    +BB^{\mathsf T}\otimes CJ_3
  =AB^{\mathsf T}\otimes J_3.
\end{align*}
They are equal by \eqref{eq:general-cubic-pair}. The two norm
expansions are
\begin{align*}
 A'A'^{\mathsf T}&=3BB^{\mathsf T}\otimes J_3,\\
 B'B'^{\mathsf T}
 &=AA^{\mathsf T}\otimes I_3
   +AB^{\mathsf T}\otimes C^{\mathsf T}
   +BA^{\mathsf T}\otimes C
   +BB^{\mathsf T}\otimes CC^{\mathsf T}\\
 &=AA^{\mathsf T}\otimes I_3
   +BB^{\mathsf T}\otimes(3I_3-J_3).
\end{align*}
In the last equality, the two mixed terms cancel because
$C^{\mathsf T}=-C$ and $AB^{\mathsf T}=BA^{\mathsf T}$.
It follows that
\begin{align*}
 A'A'^{\mathsf T}+3B'B'^{\mathsf T}
 &=3(AA^{\mathsf T}+3BB^{\mathsf T})\otimes I_3\\
 &=12n(I_n\otimes I_3)=4(3n)I_{3n}.
\end{align*}
\end{proof}

Starting with the pair $A_0,B_0$ in Table~\ref{tab:seed13},
apply Lemma~\ref{lem:tripling-step} $r$ times, and call the result
$A_r,B_r$. Induction gives sign matrices of order $n_r=13\cdot3^r$
with
\[
 A_rB_r^{\mathsf T}=B_rA_r^{\mathsf T},\qquad
 A_rA_r^{\mathsf T}+3B_rB_r^{\mathsf T}=4n_rI_{n_r}
 \qquad(r\geq0).
\]
These identities give real Hadamard matrices directly.
The quadruple $(A_r,B_r,B_r,B_r)$ satisfies the hypotheses of
Proposition~\ref{prop:substitution}: its summed norm is the weighted
norm above, and the mixed-product relations reduce to
$A_rB_r^{\mathsf T}=B_rA_r^{\mathsf T}$ or have both sides equal to
$B_rB_r^{\mathsf T}$. Hence
\[
 \widetilde H_r=X_0\otimes A_r+(X_1+X_2+X_3)\otimes B_r
\]
is a real Hadamard matrix of order $2524n_r=32812\cdot3^r$.
The Lean proof verifies this construction for every $r$. It also verifies
the sixth-root realization below, which gives another explicit matrix
at each of the same orders.

For the scalar interpretation of $A_r,B_r$, put
\[
 W_r=\frac{A_r+\xi B_r}{2},\qquad N_r=\zeta^{-1}W_r.
\]
Since $A_r,B_r$ are real matrices and $\bar\xi=-\xi$, multiplication
gives
\begin{align*}
 W_rW_r^*
 &=\frac14\left(A_rA_r^{\mathsf T}+3B_rB_r^{\mathsf T}
       +\xi(B_rA_r^{\mathsf T}-A_rB_r^{\mathsf T})\right)\\
 &=n_rI_{n_r}.
\end{align*}
Each entry of $W_r$ is one of
$\zeta,\bar\zeta,-\zeta,-\bar\zeta$, because its real and imaginary
parts are respectively $\pm1/2$ and $\pm\sqrt3/2$.
Also $\bar\zeta/\zeta=-\zeta$, as follows from
$\zeta^3=-1$ and $\bar\zeta=\zeta^{-1}$. It follows that every entry
of $N_r$ belongs to the four scalars \eqref{eq:four-scalars}.
Multiplication by $\zeta^{-1}$ has absolute value $1$, so
$N_rN_r^*=n_rI_{n_r}$ as well. The blocks
\[
 H^{(r)}_{ij}=\rho\bigl((N_r)_{ij}\bigr)P
\]
are all $P,Q,-P$ or $-Q$ and form a real Hadamard matrix of order
\[
 d n_r=2524\cdot13\cdot3^r=32812\cdot3^r.
\]
Thus the cubic family exists for every $r\geq0$, with orders
$32812$, $98436$ and $295308$ at $r=0,1,2$.

\section{Paired-design data and finite-field recipes}\label{app:paired-details}

\subsection{A conditional paired-design construction}\label{sec:paired-design}

A coefficient design of order 20 gives the fifteen Hadamard orders in
the table below. Twelve are new and three are known. We call a real
Hadamard matrix \emph{paired} if its rows and columns have partitions into
pairs for which every resulting $2\times2$ block is Hadamard. The
partitions for rows and columns may differ, and block determinants may
have either sign. We use Kline's paired-transfer theorem
\cite[Theorem~1]{kline-paired}: for odd $m\geq3$, a paired real Hadamard
matrix of order $2(m-1)$ and a symmetric or skew-symmetric conference
matrix of order $m+1$ give a real Hadamard matrix of order $8m$.
The quaternary-input case is Miyamoto's earlier construction; the cited
extension permits both signs of the paired-block determinants.

\subsubsection{The order-20 coefficient design and its pairing}

On $\mathbb Z/5\mathbb Z$, take the four rows
\[
 a_0=(1,0,0,0,0),\quad a_1=(0,1,1,0,0),\quad
 a_2=(0,0,0,1,-1),\quad a_3=(0,0,0,0,0).
\]
Their supports partition the five coordinates and their summed periodic
correlation is $5\delta_{s,0}$. In the notation of \eqref{eq:GS}, with
back-diagonal reversal $u+v=4$, put
\[
\begin{aligned}
 E_0&=\GS(a_0,a_1,a_2,a_3),&
 E_1&=\GS(a_1,-a_0,a_3,-a_2),\\
 E_2&=\GS(a_2,-a_3,-a_0,a_1),&
 E_3&=\GS(a_3,a_2,-a_1,-a_0).
\end{aligned}
\]
These are order-$20$ matrices with disjoint signed supports covering all
positions. The Cooper--Wallis coefficient identities are
\begin{equation}\label{eq:paired-coefficients}
 E_jE_j^{\mathsf T}=5I_{20},\qquad
 E_iE_j^{\mathsf T}+E_jE_i^{\mathsf T}=0\quad(i\ne j).
\end{equation}
They can also be checked directly from the five-entry rows, as in
Appendix~\ref{app:paired-integer} below. Encode their signed partition by
$L_{a,b}=\sum_{j=0}^3(j+1)(E_j)_{a,b}$; thus an entry $\pm(j+1)$
means $\pm x_j$ in the coefficient design.

Use the following ordered row and column pair partitions of
$\{0,\ldots,19\}$:
\[
\begin{aligned}
\mathcal R={}&((0,12),(1,11),(2,10),(3,14),(4,13),\\
 &\hspace{19mm}(5,15),(6,19),(7,18),(8,17),(9,16)),\\
\mathcal C={}&((19,7),(6,15),(1,12),(5,16),(0,13),\\
 &\hspace{19mm}(2,11),(8,18),(17,9),(3,10),(4,14)).
\end{aligned}
\]
For each of the $100$ resulting $2\times2$ coefficient blocks, the
product of its four coefficient signs is $-1$. After identifying
$x_0=x_1$, each remaining variable occurs an even number of times in
that block. Appendix~\ref{app:paired-integer} checks these assertions for every block
of $L$ and verifies both partitions.

Let $A_0,A_1,A_2,A_3$ be a Williamson-type quadruple of order $w$ with
$A_0=A_1$. Thus its entries are signs, its summed row Gram is $4wI_w$,
and $A_iA_j^{\mathsf T}=A_jA_i^{\mathsf T}$. The cancellation in
Proposition~\ref{prop:substitution}, now using
\eqref{eq:paired-coefficients}, gives
\[
 H=\sum_{j=0}^3E_j\otimes A_j,\qquad
 HH^{\mathsf T}=20wI_{20w}.
\]
Pair rows $(\mathcal R_i(0),u),(\mathcal R_i(1),u)$ for every internal
index $u$, and pair columns $(\mathcal C_j(0),v),(\mathcal C_j(1),v)$
for every $v$. In each sign block, equal variable labels have the same internal
indices. Each substituted variable therefore occurs to an even power
and contributes $1$ to the product. The product of all four entries is
then $-1$. A $2\times2$ sign matrix with product $-1$ has orthogonal
rows, proving that $H$ is paired.

\subsubsection{Explicit repeated-member inputs}

We use classical repeated-member Williamson quadruples
\cite{turyn1972}. The following finite-field formulas, also used
in \cite[Appendix~A]{kline-15896}, specify the fifteen inputs.
For each row of the table, work in
$K=\F_r[\alpha]/(\alpha^2-d)$, let $w=(r+1)/2$, and put
$g=c+\alpha$. The listed $d$ is a nonsquare, $g$ has order $r^2-1$,
and $g^w=\delta\alpha$:
\[
\begin{array}{r|r|r|r|r|r|r|l}
 r&d&c&\delta&w&m=10w+1&8m&Status\\\hline
 653&2&2&1&327&3271&26168&\text{New}\\
 673&5&4&230&337&3371&26968&\text{New}\\
 1069&2&3&730&535&5351&42808&\text{New}\\
 1117&2&2&1&559&5591&44728&\text{New}\\
 1373&2&12&1335&687&6871&54968&\text{Known}\\
 1381&2&2&1380&691&6911&55288&\text{New}\\
 1657&5&4&365&829&8291&66328&\text{New}\\
 1877&2&2&1876&939&9391&75128&\text{New}\\
 2017&5&5&2&1009&10091&80728&\text{New}\\
 2053&2&2&2052&1027&10271&82168&\text{New}\\
 2153&3&5&1906&1077&10771&86168&\text{New}\\
 2213&2&2&2212&1107&11071&88568&\text{Known}\\
 2281&7&9&434&1141&11411&91288&\text{New}\\
 2293&2&2&2292&1147&11471&91768&\text{New}\\
 2297&3&7&416&1149&11491&91928&\text{Known}\\
\end{array}
\]
Let $\chi_r(0)=0$ and let $\chi_r$ be the quadratic character on
$\F_r^*$. For $0\leq j\leq r$ define
\[
 b_j=\chi_r\!\left(\frac{g^{jr}-g^j}{g^w}\right).
\]
The argument is in $\F_r$: both numerator and denominator change sign
under Frobenius. With indices modulo $w$, set
\[
 h_k=(-1)^k b_{2k},\quad o_k=(-1)^k b_{2k+1},\quad
 s_k=o_{k+(w-1)/2},\quad e_k=\delta_{k,0}.
\]
The required quadruple consists of the circulants with first rows
\begin{equation}\label{eq:paired-WT-rows}
 (s,s,h+e,h-e).
\end{equation}
For each row of the table, the program below checks that these
are symmetric sign rows and that all $w$ coefficients of their summed
cyclic Gram equal $4w\delta_{s,0}$. Symmetric circulants commute, so the
amicability relations follow. The program in
Appendix~\ref{app:paired-integer} also checks every generator order and
nonsquare, and proves primality for every $r$ and $m$.

In each case the paired input has order $20w=2(m-1)$.
The primes $m$ are $3$ modulo $4$, so Paley's construction gives a
skew conference matrix of order $m+1$. Kline's theorem now gives all fifteen
real Hadamard orders $8m$ in the table. The twelve entries marked New
contribute to Theorem~\ref{thm:main}; the other three also follow from
the earlier constructions in Section~\ref{sec:known-orders}. The Gram and sign
identities prove the result without forming the final matrices.
Independent programs in the repository check every cyclic Gram
coefficient of the inputs, the finite Paley identities and the transfer
identities. The Lean proof constructs a paired input at each of these
fifteen orders and checks the transfer to a real Hadamard matrix.

\subsection{Integer check for the paired-design inputs}\label{app:paired-integer}

The following code uses the standard library and the trial-division function
\texttt{prime} printed above. It constructs the four order-$20$
coefficient matrices in the stated GS convention, checks every
coefficient Gram entry and every paired block after $x_0=x_1$, and
reconstructs all fifteen finite-field inputs. It checks each primitive
order at every prime divisor of $r^2-1$ and sums the cyclic correlations
at every shift, including zero. The sign, symmetry, pairing and norm
arguments in Section~\ref{sec:paired-design} then prove the input
Grams. Paley's conference matrices and the cited paired-transfer theorem
give all fifteen Hadamard matrices. The code uses no stored matrix or
search transcript.

{\scriptsize
\begin{verbatim}
# BEGIN_PAIRED_INPUTS
PAIR_PARAMETERS = [
    (653, 2, 2, 3271),
    (673, 5, 4, 3371),
    (1069, 2, 3, 5351),
    (1117, 2, 2, 5591),
    (1373, 2, 12, 6871),
    (1381, 2, 2, 6911),
    (1657, 5, 4, 8291),
    (1877, 2, 2, 9391),
    (2017, 5, 5, 10091),
    (2053, 2, 2, 10271),
    (2153, 3, 5, 10771),
    (2213, 2, 2, 11071),
    (2281, 7, 9, 11411),
    (2293, 2, 2, 11471),
    (2297, 3, 7, 11491),
]
T5 = [[1,0,0,0,0], [0,1,1,0,0],
      [0,0,0,1,-1], [0,0,0,0,0]]
PAIR_ROWS = [(0,12),(1,11),(2,10),(3,14),(4,13),
             (5,15),(6,19),(7,18),(8,17),(9,16)]
PAIR_COLS = [(19,7),(6,15),(1,12),(5,16),(0,13),
             (2,11),(8,18),(17,9),(3,10),(4,14)]
IX = [[0,1,2,3],[1,0,3,2],[2,3,0,1],[3,2,1,0]]
SG = [[1,1,1,1],[1,-1,1,-1],
      [1,-1,-1,1],[1,1,-1,-1]]
# GS slots: input, transpose, reversal, sign.
SL = [[(0,0,0,1),(1,0,1,1),(2,0,1,1),(3,0,1,1)],
      [(1,0,1,-1),(0,0,0,1),(3,1,1,-1),(2,1,1,1)],
      [(2,0,1,-1),(3,1,1,1),(0,0,0,1),(1,1,1,-1)],
      [(3,0,1,-1),(2,1,1,-1),(1,1,1,1),(0,0,0,1)]]
E = [[[0]*20 for i in range(20)] for v in range(4)]
for a in range(20):
    for b in range(20):
        k,tr,rev,sg = SL[a//5][b//5]
        i,j = a%5,b%5
        if rev: j=4-j
        if tr: i,j=j,i
        for v in range(4):
            E[v][a][b]=sg*SG[v][k]*T5[IX[v][k]][(j-i)%5]
        assert sum(abs(E[v][a][b]) for v in range(4))==1
for u in range(4):
    for v in range(u+1):
        for a in range(20):
            for b in range(20):
                c=sum(E[u][a][k]*E[v][b][k] for k in range(20))
                if u==v: assert c==5*(a==b)
                else:
                    c+=sum(E[v][a][k]*E[u][b][k] for k in range(20))
                    assert c==0
L=[[sum((v+1)*E[v][a][b] for v in range(4))
    for b in range(20)] for a in range(20)]
assert sorted(x for p in PAIR_ROWS for x in p)==list(range(20))
assert sorted(x for p in PAIR_COLS for x in p)==list(range(20))
for rp in PAIR_ROWS:
    for cp in PAIR_COLS:
        block=[L[a][b] for a in rp for b in cp]
        assert sum(x<0 for x in block)%2==1
        classes=[0 if abs(x)<=2 else abs(x)-1 for x in block]
        assert all(classes.count(c)%2==0 for c in (0,2,3))
paired_checked=[]
for r,d,g0,m in PAIR_PARAMETERS:
    assert prime(r) and r%4==1 and prime(m) and m%4==3
    assert pow(d,(r-1)//2,r)==r-1
    def fm(x,y):
        return ((x[0]*y[0]+d*x[1]*y[1])%r,
                (x[0]*y[1]+x[1]*y[0])%r)
    def fp(x,n):
        z=(1,0)
        while n:
            if n%2: z=fm(z,x)
            x=fm(x,x);n//=2
        return z
    N=r*r-1;left=N;factors=[];p=2
    while p*p<=left:
        if left%p==0:
            factors.append(p)
            while left%p==0: left//=p
        p+=1
    if left>1: factors.append(left)
    g=(g0,1);w=(r+1)//2
    assert fp(g,N)==(1,0)
    assert all(fp(g,N//p)!=(1,0) for p in factors)
    den=fp(g,w);assert den[0]==0 and den[1]
    inv=pow(den[1],-1,r);z=(1,0);b=[]
    for j in range(r+1):
        x=(-2*z[1]*inv)%r
        h=pow(x,(r-1)//2,r) if x else 0
        b.append(-1 if h==r-1 else h);z=fm(z,g)
    h=[(-1)**k*b[2*k] for k in range(w)]
    o=[(-1)**k*b[2*k+1] for k in range(w)]
    s=[o[(k+(w-1)//2)%w] for k in range(w)]
    rows=[s,s,[h[k]+(k==0) for k in range(w)],
              [h[k]-(k==0) for k in range(w)]]
    assert all(abs(x)==1 for row in rows for x in row)
    assert all(row[k]==row[-k%w] for row in rows for k in range(w))
    for shift in range(w):
        c=sum(row[k]*row[(k+shift)%w] for row in rows for k in range(w))
        assert c==4*w*(shift==0)
    assert m==10*w+1 and 20*w==2*(m-1)
    paired_checked.append((20*w,8*m))
PAIRED_EXPECTED = [
    (6540, 26168),
    (6740, 26968),
    (10700, 42808),
    (11180, 44728),
    (13740, 54968),
    (13820, 55288),
    (16580, 66328),
    (18780, 75128),
    (20180, 80728),
    (20540, 82168),
    (21540, 86168),
    (22140, 88568),
    (22820, 91288),
    (22940, 91768),
    (22980, 91928),
]
assert paired_checked==PAIRED_EXPECTED

KNOWN_PAIRED_SY = [(54968,6871,3435,6869),
                   (88568,11071,5535,11069),
                   (91928,11491,5745,11489)]
for n,q,w,p in KNOWN_PAIRED_SY:
    assert prime(q) and q%4==3 and prime(p) and p%4==1
    assert p==q-2 and w==(p+1)//2==(q-1)//2 and n==8*q
# END_PAIRED_INPUTS
\end{verbatim}
}

\section{Earlier constructions and matrix comparisons}\label{app:comparisons}

\subsection{Completion of the theorem and known members}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:williamson} gives thirteen orders and
Section~\ref{sec:additional-quadruples} gives twelve more.
The cubic family adds $295308=32812\cdot3^2$.
Eight further orders follow from the Spence recurrences:
\[
\begin{array}{c|r|r}
(q,r)&w_r&2524w_r\\\hline
(13,1)&91&229684\\
(17,1)&153&386172\\
(61,1)&1891&4772884\\
(101,1)&5151&13001124\\
(13,2)&1183&2985892\\
(13,3)&15379&38816596\\
(61,2)&115351&291145924\\
(109,1)&5995&15131380
\end{array}
\]
This gives thirty-four distinct orders.
Section~\ref{sec:paired-design} contributes the twelve new orders in its
table, and Section~\ref{sec:uniform-spence} contributes
$31305172$, $47251804$ and $68806764$. These fifteen orders are distinct
from the preceding thirty-four and from each other, proving the
forty-nine finite claims of Theorem~\ref{thm:main}. The sixteen Spence
specializations and the cubic recurrence give the seventeen families.
In every case we have proved sign entries and a Gram identity whose
scale equals the order. Nonsingularity follows as in Section~1.
\end{proof}

Each of the seventeen families starts at a new order, although some
later members have known orders.
For example, $32812\cdot3^3=885924$ is known by Paley's first construction,
with prime parameter $885923$, and
$153964\cdot121=18629644$ is known by Paley's second construction,
with prime parameter $9314821$. We recall both constructions below;
the integer checker verifies their prime parameters.

For an odd prime $t$, let $K_{x,y}=\chi_t(y-x)$ on $\F_t$, and let
$J_t$ be the all-one matrix. The character-sum proof in
Section~\ref{sec:spence-rigorous} applies without change to give
$KK^{\mathsf T}=tI_t-J_t$ and $KJ_t=J_tK=0$.
It does not use $\chi_t(-1)=1$ until symmetry is asserted.
The squaring map has $(t-1)/2$ nonzero values. By Lagrange's theorem
all are roots of $X^{(t-1)/2}-1$, and the degree bound for polynomial
roots shows that these are precisely its roots. Therefore
$\chi_t(a)=a^{(t-1)/2}$ for $a\ne0$, with the two values interpreted
as the integer signs. In particular,
$\chi_t(-1)=(-1)^{(t-1)/2}$.

If $t\equiv3\pmod4$, then $K^{\mathsf T}=-K$.
Let $\mathbf1$ denote the column of $t$ ones. The sign matrix
\[
 B=\begin{pmatrix}1&\mathbf1^{\mathsf T}\\
                  \mathbf1&K-I_t\end{pmatrix}
\]
has order $t+1$. Its upper-left Gram entry is $t+1$, its off-diagonal
Gram blocks vanish because the rows of $K-I_t$ sum to $-1$, and its
lower-right Gram block is
\[
 J_t+(K-I_t)(K^{\mathsf T}-I_t)
 =J_t+KK^{\mathsf T}+I_t=(t+1)I_t.
\]
This is Paley's first construction~\cite{paley}. Taking $t=885923$ gives order $885924$.

If $t\equiv1\pmod4$, then $K^{\mathsf T}=K$ and the matrix
\[
 C=\begin{pmatrix}0&\mathbf1^{\mathsf T}\\\mathbf1&K\end{pmatrix}
\]
is symmetric, has zero diagonal and sign off-diagonal entries, and
satisfies $C^2=tI_{t+1}$. Indeed the off-diagonal blocks vanish by
$K\mathbf1=0$, and the lower-right block is
$J_t+K^2=tI_t$. With $I=I_{t+1}$, form
\[
 B=\begin{pmatrix}C+I&C-I\\C-I&-C-I\end{pmatrix}.
\]
Both $C+I$ and $C-I$ are sign matrices. A diagonal Gram block of $B$
is $(C+I)^2+(C-I)^2=2(t+1)I$, and an off-diagonal block is
$(C+I)(C-I)-(C-I)(C+I)=0$. This proves Paley's second construction~\cite{paley}.
The value $t=9314821$ gives order $2(t+1)=18629644$.
The trial-division code proves that both parameters are prime.

The length-$127$ construction gives a separate T-matrix result, not a
new Hadamard order. For example, the order-$3$ quadruple in
Section~\ref{sec:williamson} and Proposition~\ref{prop:substitution}
give a Hadamard matrix of the known order $4\cdot127\cdot3=1524$.
The dated survey~\cite{survey}, Table~3, lists $127$ as its smallest open
\emph{periodic} T-matrix order. Its Table~5 lists $631$ in the unresolved
$4\cdot3p$ row; the other records consulted on 24 November 2026 also
list order $7572$ as unresolved~\cite{explorer,frontier}.
The next subsection lists the earlier constructions we found for the
known orders. The repository contains the dated literature checks for
all finite orders considered here.

\subsection{Recovered known orders and matrix equivalence}\label{sec:known-orders}

\subsubsection{The thirty-seven known orders}

The same constructions also give real Hadamard matrices at the
thirty-seven known orders in Table~\ref{tab:known-orders}. Together with the
forty-nine new orders in Theorem~\ref{thm:main}, these give eighty-six
distinct orders. We count repeated orders once and count only the finite
examples checked individually, rather than all members of the infinite
families.

In the table, Paley I has
order $q+1$ for a prime $q\equiv3\pmod4$, and Paley II has order
$2(q+1)$ for a prime $q\equiv1\pmod4$; their Gram calculations were
given above. The Paley-block product uses $q\equiv3\pmod8$ and a
classical T-matrix input of length $t$ to give order $(q+1)t$;
see Seberry--Yamada, Theorem~4~\cite{seberry-yamada-1990}, and the
Paley-block formulation in~\cite{survey}.
The Cooper--Wallis construction combines T-matrices of length $t$
with a Williamson-type quadruple of order $w$ to give order
$4tw$~\cite{cooperwallis}. In the rows marked ``CW/TW'', the latter
quadruple is supplied by the Turyn--Whiteman construction, with
$w=(q+1)/2$ for the indicated prime $q\equiv1\pmod4$
\cite{turyn1972,whiteman1973}.
The rows marked ``SY/TW'' use Seberry--Yamada's construction
\cite[Lemma~8.12]{seberry-yamada-1992}, which gives order $8q$ from a
Williamson-type quadruple of order $(q-1)/2$ and the conference input;
see also the Seberry--Yamada row of \cite[Table~4]{survey}.
Here $q$ is prime and $q\equiv3\pmod4$, so Paley supplies that input.
Turyn supplies the quadruple of order $w=(p+1)/2=(q-1)/2$ because
$p=q-2$ is prime and $p\equiv1\pmod4$. The three pairs $(q,p)$ are
$(6871,6869)$, $(11071,11069)$ and $(11491,11489)$. The integer
verifier checks all six primes and all three order formulas.

All T-matrix lengths $t\leq19$ used in the table are classical
\cite{cooperwallis}. For $t=113$, Best et al., Corollary~5.1
\cite{best2013}, construct the required T-sequences from base sequences
of lengths $75,75,38,38$. Aperiodic T-sequences also satisfy the
periodic correlation identity used here: at a nonzero shift $s$, the
periodic sum is the sum of the two aperiodic correlations at shifts
$s$ and $t-s$, both of which vanish.

The order-$8636$ row uses a previously known Williamson-type quadruple
of order $127$~\cite{djokovic2009}, not the new T-matrices of length
$127$ proved in this paper. The order-$2524$ row refers to the cyclic
supplementary difference sets and Goethals--Seidel construction of
\DJ{}okovi\'c, Golubitsky and Kotsireas~\cite{djk2014}, Section~3.3.
Their cyclic group has order $v=631$, and their block sizes are
$315,330,330,330$ in $\mathbb Z/v\mathbb Z$;
the common difference multiplicity is $674$.

\begin{longtable}{rll}
\caption{Recovered known orders and positive prior constructions.
``CW'' denotes Cooper--Wallis; ``TW'' denotes Turyn--Whiteman.
The parameters have the meanings specified above.}\label{tab:known-orders}\\
Order & Prior construction & Parameters\\\hline
\endfirsthead
Order & Prior construction & Parameters\\\hline
\endhead
1524 & Paley I & $q=1523$ \\
2524 & Cyclic difference sets & $v=631$ \\
3252 & Paley I & $q=3251$ \\
6564 & Paley I & $q=6563$ \\
8636 & CW & $t=17,\ w=127$ \\
12620 & Paley I & $q=12619$ \\
27764 & Paley I & $q=27763$ \\
37860 & Paley-block product & $q=12619,\ t=3$ \\
47956 & Paley II & $q=23977$ \\
53004 & Paley I & $q=53003$ \\
54968 & SY/TW & $q=6871,\ w=3435,\ p=6869$ \\
63100 & Paley-block product & $q=12619,\ t=5$ \\
68148 & Paley I & $q=68147$ \\
83292 & Paley-block product & $q=27763,\ t=3$ \\
88340 & Paley I & $q=88339$ \\
88568 & SY/TW & $q=11071,\ w=5535,\ p=11069$ \\
91928 & SY/TW & $q=11491,\ w=5745,\ p=11489$ \\
103484 & Paley I & $q=103483$ \\
113580 & Paley-block product & $q=12619,\ t=9$ \\
123676 & Paley II & $q=61837$ \\
138820 & Paley-block product & $q=27763,\ t=5$ \\
143868 & Paley II & $q=71933$ \\
159012 & Paley-block product & $q=53003,\ t=3$ \\
164060 & Paley-block product & $q=12619,\ t=13$ \\
239780 & Paley I & $q=239779$ \\
335692 & CW/TW & $t=7,\ w=11989,\ q=23977$ \\
456844 & Paley II & $q=228421$ \\
820300 & Paley II & $q=410149$ \\
885924 & Paley I & $q=885923$ \\
3611844 & CW/TW & $t=9,\ w=100329,\ q=200657$ \\
6564924 & CW/TW & $t=9,\ w=182359,\ q=364717$ \\
6817324 & Paley II & $q=3408661$ \\
11996572 & CW/TW & $t=7,\ w=428449,\ q=856897$ \\
16257084 & CW/TW & $t=113,\ w=35967,\ q=71933$ \\
18629644 & Paley II & $q=9314821$ \\
23859372 & Paley I & $q=23859371$ \\
41572804 & CW/TW & $t=13,\ w=799477,\ q=1598953$ \\
\hline
\end{longtable}

The verification programs in the repository check the integer order
formulas, prime parameters and congruences in this table, and link each
order to its construction certificate. The dated verification records cover the original thirty-one orders,
the three paired-design examples and the three added Spence members.
These earlier constructions establish existence at the same orders;
whether their matrices are equivalent to ours is a separate question.

\subsubsection{Comparing the three paired-design examples}

For the three SY/TW rows, we reconstruct the classical
quaternary-input representatives using the universal quaternion coefficient
design of order $4$ and the Turyn inputs above. Direct integer calculations
verify their cyclic Grams and the required transfer identities. To compare
the labelled matrices, normalize a sign matrix by
$\widehat H_{ij}=H_{00}H_{i0}H_{0j}H_{ij}$, making its first row and
column positive. Exact entry evaluation gives
\[
\begin{array}{r|r|r|r|r}
\text{Order}&i&j&\widehat H_{ij}\text{ (classical)}&
\widehat H_{ij}\text{ (paired design)}\\\hline
54968&53471&42200&-1&1\\
88568&56989&814&1&-1\\
91928&59151&845&-1&1
\end{array}
\]
The normalized labelled matrices therefore differ at the displayed entries.
They may still be Hadamard equivalent, since independent row and column
permutations and sign changes are allowed. The public repository contains
the classical construction data and the exact entry comparisons alongside
the paired-design constructions.

\subsubsection{A separate historical claim at order 41368}

The same coefficient pairing and repeated-member construction gives
a Hadamard matrix of order $41368$, using
$r=1033$, $d=5$, $g=4+\alpha$, $w=517$ and Paley prime $m=5171$.
Pender's university-hosted \emph{Balanced Group Matrices: Theory and
Applications}~\cite[p.~79; PDF p.~94]{pender} explicitly lists $5171(3)$
under its convention $n(t)=2^t n$ for real Hadamard orders. We therefore
exclude $41368$ from the new orders above. We have not recovered the
parameters or matrix underlying Pender's claim, so we cannot yet compare
the two matrices for equality or Hadamard equivalence. We discuss this
case separately from the thirty-seven orders with explicit prior
constructions in Table~\ref{tab:known-orders}.

\subsubsection{An inequivalence at order \texorpdfstring{$885924$}{885924}}

Two real Hadamard matrices $H,K$ of the same order are
\emph{Hadamard equivalent} if $K=UHV$ for signed permutation matrices
$U,V$. A signed permutation matrix has exactly one nonzero entry in
every row and column, and that entry is $1$ or $-1$; multiplication by
such matrices permutes and changes signs of rows and columns.
Their reductions modulo $3$ are invertible, so equivalent matrices
have the same rank over $\F_3$.
For the order-$885924$ member, this invariant distinguishes the
sixth-root representative $H^{(3)}$ of Section~\ref{sec:cubic-family}
from the standard Paley matrix.

\begin{proposition}\label{prop:inequivalent-paley}
The matrix $H^{(3)}$ of order $885924$ has rank $246090$ over $\F_3$.
Every skew Hadamard matrix of that order has rank $442962$ over $\F_3$.
In particular, $H^{(3)}$ is not Hadamard equivalent to the Paley I
matrix with prime parameter $885923$.
\end{proposition}

\begin{proof}
Keep the integral sign matrices $P,Q$ and $d=2524$ from
\eqref{eq:frame}. Rational matrices whose denominators are not divisible
by $3$ can be reduced modulo $3$.
The identity $PP^{\mathsf T}=dI$ implies that $P$ is invertible over
$\F_3$, since $3$ does not divide $d$. Put $M=P+Q$.
Equation~\eqref{eq:frame} gives
\[
 MM^{\mathsf T}=3dI_d.
\]
The row space of $M$ modulo $3$ is therefore totally isotropic for the
nondegenerate standard bilinear form on $\F_3^d$: every two of its
vectors have dot product zero. Its dimension $r$ is at most $d/2$,
since that space is contained in its orthogonal complement, of
dimension $d-r$.

For the reverse inequality, taking determinants gives
$(\det M)^2=(3d)^d$. If $v_3(a)$ denotes the exponent of $3$ in a
nonzero integer $a$, this implies $v_3(\det M)=d/2$.
An integral $d\times d$ matrix of rank $r$ modulo $3$ satisfies
$3^{d-r}\mid\det M$. Indeed, perform Gaussian row elimination modulo
$3$ and lift its operations to integer row operations. The operations
are row swaps, multiplication of a row by $-1$, and addition of an
integer multiple of one row to another. Their determinants are $1$ or
$-1$, and the final $d-r$ rows have all entries divisible by $3$.
Factoring $3$ from those rows proves the divisibility. Thus
$d-r\leq v_3(\det M)=d/2$, and $r=d/2=1262$.

Recall $R=QP^{-1}$, so $R^2-R+I=0$. Over $\F_3$ put
$E=R+I=MP^{-1}$. Then $E^2=0$ and $\operatorname{rank}E=1262$.
Its image and kernel both have dimension $1262$, and its image is
contained in its kernel, so they are equal. Choose a basis $u_i$ of
this space and choose $v_i$ with $Ev_i=u_i$. The vectors $u_i,v_i$
are a basis of $\F_3^d$: applying $E$ to a linear relation first kills
all coefficients of the $v_i$, and independence of the $u_i$ kills
the rest. In this basis $E$ is a direct sum of $1262$ copies of
$\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$.
Consequently the action of $\zeta$ is a direct sum of copies of
$-I_2+\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$.

Let $A=A_3,B=B_3$ be obtained by three applications of
Lemma~\ref{lem:tripling-step} to Table~\ref{tab:seed13}; their order
is $351$. The sixth-root source is
$N_3=\zeta^{-1}(A+\xi B)/2$, where $\xi=2\zeta-1$.
On each two-dimensional summand write $\zeta=-1+\epsilon$, where
$\epsilon^2=0$. Then $\xi=2\epsilon$ over $\F_3$.
Multiplication by $\zeta^{-1}/2$ is invertible, so the regular action
of $N_3$ has the same rank as $A+2\epsilon B$. In the ordered basis
$(\epsilon,1)$, the latter has block matrix
\[
 \begin{pmatrix}A&2B\\0&A\end{pmatrix}.
\]
Conjugating by $\operatorname{diag}(2I_{351},I_{351})$ replaces
$2B$ by $B$ over $\F_3$. Therefore it has the same rank as
\begin{equation}\label{eq:source351-mod3}
 T=\begin{pmatrix}A&B\\0&A\end{pmatrix}\in M_{702}(\F_3).
\end{equation}
Direct calculation gives $\operatorname{rank}T=195$.
The repository's rank checker reproduces this calculation from the printed
sign rows and the tripling formula. It takes $195$ selected
columns $U$ of $T$, constructs a matrix $V$ and a left inverse $L$, and verifies
$T=UV$ and $LU=I_{195}$ over $\F_3$, proving both rank bounds.
The certificate records the selected column indices and factor hashes;
the specified elimination algorithm regenerates the factors.
The largest matrix in this calculation has order $702$.

The resulting real matrix is
$H^{(3)}=\rho(N_3)(I_{351}\otimes P)$. Its right factor is invertible
modulo $3$, and the preceding decomposition of the scalar action
therefore gives
\[
 \operatorname{rank}_{\F_3}H^{(3)}=1262\operatorname{rank}_{\F_3}T
 =1262\cdot195=246090.
\]

A \emph{skew Hadamard matrix} $K$ of order $h$ satisfies
$K+K^{\mathsf T}=2I_h$ as well as $KK^{\mathsf T}=hI_h$.
When $3\mid h$, the latter identity implies
$\operatorname{rank}_{\F_3}K\leq h/2$ by the same isotropic-space
argument used above. The first identity gives the reverse bound:
\[
 h=\operatorname{rank}_{\F_3}(2I_h)
 =\operatorname{rank}_{\F_3}(K+K^{\mathsf T})
 \leq2\operatorname{rank}_{\F_3}K.
\]
Thus its rank is $h/2$. The Paley I matrix displayed above becomes
skew after changing the signs of all rows other than the first.
Indeed its first off-diagonal row and column then cancel in the sum
with its transpose, and its lower-right block has diagonal $1$ and
skew off-diagonal part. With $h=885924$ this gives rank $442962$.
The two ranks differ, proving the assertion.
\end{proof}

Thus our matrix is inequivalent to every skew Hadamard matrix of this
order, including the standard Paley matrix. Other previously known
equivalence classes may exist. At the other thirty-six known orders,
equivalence with earlier matrices remains unsettled.

\section{Formal verification and reproducibility}\label{app:verification-details}

\subsection{Running the verification programs}
\label{app:running-checks}

The repository~\cite{butson-towers} contains the current construction
programs and a frozen portable Lean package. The following commands use
the source snapshot tagged \texttt{hexagon-2611.01070-v4-code}.
Obtain that snapshot with
\begin{verbatim}
git clone --branch hexagon-2611.01070-v4-code \
  https://github.com/sashakolpakov/butson_towers.git
cd butson_towers
\end{verbatim}
Then use Python 3.11 or later for the repository programs.

\paragraph{Finite inputs and current constructions.}
The quickest check uses only Python's standard library:
\begin{verbatim}
python3 scripts/verify_manuscript_data.py
\end{verbatim}
It reconstructs the printed finite inputs and reports
\texttt{"all\_checks\_passed": true}. Its checks include the source
correlations, the strong starter identities, the paired-design inputs
and the six smaller first Spence expansions. It needs no external data
or network connection once the source file has been obtained.

For the reconstruction programs, create an environment and install the
repository's runtime dependencies, NumPy and SymPy:
\begin{verbatim}
python3 -m venv .venv
. .venv/bin/activate
python -m pip install -e .
python -m experiments.scalar_lift.extended_family_inventory
python -m experiments.scalar_lift.paired_completed_orders
python -m experiments.scalar_lift.extended_spence_families \
  --output /tmp/extended-spence.json
\end{verbatim}
The inventory check reports 86 distinct orders, comprising 49 new and
37 known orders, and 17 listed families. The paired-design command
checks all fifteen inputs and transfers. The Spence command reconstructs
the eight added starters,
verifies their core identities and six first expansions, and writes a
new certificate. For the two larger parameters, the first-step
coefficient rows are not computed. The source and block identities
checked here prove the high-order Gram identities without forming the
dense final Hadamard matrices. Installing dependencies may require
network access; the checks themselves use local data.

\paragraph{The portable Lean package.}
The archive is in
\path{release/additional_source_verification/}, with filename
\path{butson-towers-additional-sources.zip}. Its SHA256 is
\begin{center}\small\texttt{6ff9f98c20fa577dcb9c756e0c904d85b4c57c23f62238450cd3fe7e0f69f1e5}.\end{center}
For the full proof build, Git and elan must also be installed.
From the repository root, extract the archive into a fresh directory and run:
\begin{verbatim}
cd release/additional_source_verification
python3 -m zipfile -e butson-towers-additional-sources.zip \
  /tmp/butson-lean
cd /tmp/butson-lean/butson-towers-additional-sources
python3 verify.py --check-only
elan toolchain install leanprover/lean4:v4.32.0
python3 verify.py --report /tmp/butson-lean-report.json
\end{verbatim}
The extracted package also works without the rest of the repository.
The first check requires only Python 3.10 or later: it verifies the
payload hashes, import closure and agreement of the public data with
the Lean literals. It reports \texttt{success: true} and
\texttt{kernel\_checked: false}; this is not a proof compilation.

Full verification requires Git and elan/Lake with
\texttt{leanprover/lean4:v4.32.0}. It builds the project proofs and runs
the three axiom audits, reporting 143 checked statements, including
48 additional-source statements. The pinned dependencies and their
compiled caches are downloaded on the first run. Matching local
dependency checkouts can instead be supplied with
\texttt{--cache-dir /path/to/.lake/packages}; the verifier checks their
revisions before using them. The package's own proof modules are built
from source even when dependency caches are reused. From an initialized
repository checkout,
\texttt{./scripts/check\_formal.sh} performs the corresponding build and
audits directly.

This frozen package proves the original 34 finite existence statements
and nine families. The
\href{https://github.com/sashakolpakov/butson_towers/blob/6e57f674312be145bea45dc99ca57f6bf7a66183/search/docs/FORMALIZATION.md}{complete Lean inventory}
also covers the paired constructions and the uniform prime-power theorem.
To check all 86 orders and seventeen families, run the following commands
from the root of the clone obtained above.
\begin{verbatim}
git worktree add --detach ../butson-lean-audit \
  6e57f674312be145bea45dc99ca57f6bf7a66183
cd ../butson-lean-audit
./scripts/check_formal.sh
\end{verbatim}

\subsection{Verification and availability}\label{sec:verification}

The proofs use the printed finite inputs, the matrix identities proved
above and the cited paired-transfer theorem. The programs printed here
or supplied in the public repository repeat the finite integer
calculations. Even at order $291145924$, the recurrence and block Gram
calculation prove orthogonality and sign entries without storing the full
matrix or checking its rows one by one.

The public repository~\cite{butson-towers} contains the integer
checker \texttt{scripts/verify\_manuscript\_data.py}, reconstruction programs,
finite data, literature comparisons and independent verification programs.
All paths in this subsection are relative to the repository root.
For the saved order-$7572$ matrix, a separate integer calculation checked all
$\binom{7572}{2}=28\,663\,806$ distinct row pairs and found zero inner
products. The matrix and its hashes are
in \texttt{artifacts/hadamard-7572/}.
The existence proofs depend only on direct verification of the fixed
functions, not on the search that found them.

The formal development uses Lean~4.32.0. Its pinned mathlib revision is
\begin{center}\small\texttt{81a5d257c8e410db227a6665ed08f64fea08e997}.\end{center}
The frozen package proves the original thirty-four existence statements
and nine families for every nonnegative integer parameter. Its finite
inputs include T127 and T631, $27$ Williamson
quadruples, twelve additional symmetric amicable quadruples, eight
strong starters and the order-$13$ pair. The proofs establish
the Gram identities and sign entries.

The current development proves existence for all 86 orders in the two
lists and for every member of the seventeen selected families. In the
additional Spence cases it builds a repeated-member starter directly
from a finite field. In the paired cases it combines that starter with
the order-$20$ coefficient arrays and proves the bordered transfer.
These proofs allow a different basis for the starter. The integer
replay checks the particular representatives used in this paper,
including the rank calculation in Proposition~\ref{prop:inequivalent-paley}.
Lean also checks the saved matrix using its own reversal convention
$u+v=-1$. It derives its ternary rank $1262\cdot195=246090$ and proves
rank $442962$ for every skew Hadamard matrix of this order, including
the Paley representative.
The priority statements rest on the literature checks in Section~1.

The general Goethals--Seidel proof uses the reversal $u+v=0$. Its convention lemmas
recover the reversal $u+v=-1$ used here by simultaneous row and column
translation by $316$ modulo $631$, or $64$ modulo $127$.
It verifies the character matrices from their explicit integer
rows; the general character-sum argument is proved separately above.
The repository also records the correspondence between the manuscript
and the formal statements.

The directory \texttt{release/additional\_source\_verification/}
contains the Lean sources, pinned dependency versions and a program for
reproducing the verification.
The audit covers $143$ selected statements: $85$ original statements,
ten rational sixth-root matrix identities and $48$ additional source and
recurrence statements. The sources compiled successfully after extraction
into a fresh directory. Each audited statement uses only Lean's standard
axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound};
the audit lists these dependencies for each statement. The ten rational
matrix identities use the proved $P,Q$ identities and $d\ne0$.
The current repository also checks the quadratic field, its Hermitian form
on the $2524$ rational coordinates, the sixth-root construction at order
$7572$, and the cubic representatives of \eqref{eq:cubic-representative-main}
at every iteration. For the third iterate it identifies each field block
with the stored representative used in the ternary-rank comparison.
The general transfer for an arbitrary incoming Hermitian matrix is proved in \path{HermitianRestriction.lean}.
The repository gives instructions for repeating the build and axiom check
and preserves the earlier proof and construction records unchanged.

\end{document}